\documentclass[11pt,reqno]{amsart}

\newcommand{\AuthorName}{Jacob H. Johnson}
\newcommand{\HumanCheck}{No part of the paper had been verified by a human when this
  version was prepared.}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1.15in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Kodaira fibrations of small fibre genus over curves of genus 2 and 3},
  pdfauthor={Jacob H. Johnson}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\setlist[enumerate]{leftmargin=2.2em}

\newcommand{\F}{\mathbb{F}_2}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\fl}{^{\flat}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\ol}[1]{\overline{#1}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\id}{id}

\begin{document}

\title[Kodaira fibrations of small fibre genus over curves of genus 2 and 3]{Kodaira fibrations of
small fibre genus\\ over curves of genus $2$ and $3$}

\author{\AuthorName}
\thanks{This paper was produced with an AI system; see the statement on the use of AI before the
references.}
\date{31 December 2026}

\begin{abstract}
A Kodaira fibration is a smooth holomorphic fibration of a compact complex surface over a curve which
is not isotrivial. We construct Kodaira fibrations whose fibre genus, base genus and signature are
$(8,2,4)$, $(7,3,8)$, $(8,3,12)$ and $(13,2,8)$. These four pairs of genera are among the $19$ pairs for
which Baykur and Korkmaz left open the existence of a surface bundle over a surface with non-zero
signature; we also point out that a recent surface of Pirruccello settles a fifth pair, $(11,2)$. Our
surfaces are double covers of an \'etale $(\Z/2)^r$-cover $Z$ of a product of two curves, branched over
the preimage of a curve $D$, where $Z$ is not pulled back from one of the factors. For three of the
surfaces $D$ is a union of graphs already used by Catanese--Rollenske and by Lee--L\"onne--Rollenske,
and the choice of $Z$ lowers the degree: $Z$ is defined by $2$-torsion classes which mix the two
factors, as in Pirruccello's treatment of the diagonal, or is a product of double covers of both
factors. For instance, the Atiyah--Kodaira configuration on a curve of genus $3$ with a free involution
already gives signature $8$. For the surface with fibre genus $8$ over a curve of genus $2$, $D$ is
\'etale over the base only and comes from the Galois closure of a quartic polynomial. The proofs are
short computations with $2$-torsion points of hyperelliptic curves; an ancillary script re-checks them.
\end{abstract}

\maketitle

\section{Introduction}

Throughout this paper a \emph{curve} is a smooth connected projective curve over $\C$. A \emph{Kodaira
fibration} is a holomorphic submersion $f\colon S\to B$ with connected fibres from a compact complex
surface onto a curve which is not isotrivial, that is, whose fibres are not all isomorphic. Topologically,
$S$ is then a surface bundle over a surface. Kodaira \cite{Kod} and Atiyah \cite{Ati} found the first
examples, in order to show that the signature $\sigma$ is not multiplicative in fibre bundles. If $g$ is the
genus of the fibres and $b$ the genus of $B$, then $g\ge 3$ and $b\ge 2$ (Kas \cite{Kas}; see
\cite[Remark~2.3]{CR}), the topological Euler number is $e(S)=4(g-1)(b-1)$, and $\sigma(S)$ is positive
and divisible by $4$ (see \cite[Section~1]{LLR} for the positivity and \cite{Mey} for the
divisibility). We refer to the survey \cite{Cat} for background.

It is a natural problem to find Kodaira fibrations, and more generally surface bundles over surfaces
with $\sigma\neq0$, for which $g$, $b$ and $\sigma$ are small. On the holomorphic side, Bryan and Donagi \cite{BD}
gave the first examples over a base of genus~$2$, Catanese and
Rollenske \cite{CR} introduced double \'etale Kodaira fibrations and their ``tautological construction'',
and Lee, L\"onne and Rollenske \cite{LLR} made the \'etale pull-back in this construction explicit and
obtained examples with $\sigma=16$ \cite[Table~3]{LLR}. Polizzi and Sabatino \cite[Theorems~4.5 and~4.7]{PS}
studied Galois covers of $\Sigma_b\times\Sigma_b$ branched over the diagonal: the Galois group has order at
least $32$, with equality exactly for extra-special groups, and for $b=2$ these groups give double Kodaira
fibrations with $\sigma=16$ and fibre genus $41$; they remarked that no Kodaira fibred surface with
$\sigma\le 12$ was known \cite[Introduction]{PS}. Earlier covers of this kind, with Heisenberg groups
as Galois groups, are due to Causin and Polizzi \cite{CP}, and the groups of order at most $127$ which
occur are classified in \cite{PS2,PS3}. Very recently Pirruccello \cite[Theorem~1]{Pir} gave, for every curve $X$ of
genus $2$, a cover $S\to X\times X$ of degree $8$ branched over the diagonal for which both projections
$S\to X$ are Kodaira fibrations with fibre genus $11$ and $\sigma(S)=4$; this cover is not Galois \cite[Remark~4]{Pir}. On the
topological side, Baykur and Korkmaz \cite[Theorem~1]{BK} proved that a $\Sigma_g$-bundle over $\Sigma_h$
with positive signature exists whenever
\begin{equation}\label{eq:BK}
  g\ge 15,\ h=2;\qquad g\ge 9,\ h=3;\qquad g\ge 4,\ h=4;\qquad g\ge 3,\ h\ge 5 .
\end{equation}
We refer to \cite{BK} for the earlier constructions.

\subsection{Results}
Our main result adds four surfaces to this list.

\begin{theorem}\label{thm:main}
There are compact complex surfaces $S_A$, $S_B$, $S_C$, $S_D$ with the following properties.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item Let $X$ be one of the curves $y^2=x^6+ax^3+1$, $a\in\C\setminus\{\pm2\}$, of genus $2$. There is a
finite map $S_A\to X\times X$ of degree $8$ such that both projections $S_A\to X$ are Kodaira fibrations
with fibre genus $13$, and $\sigma(S_A)=8$.
\item Let $C$ be one of the curves $y^2=x^8+\lambda x^4+1$, $\lambda\in\C\setminus\{\pm2\}$, of genus $3$,
and let $Y$ be the quotient of $C$ by the fixed-point-free involution $(x,y)\mapsto(1/x,-y/x^4)$, a curve of
genus $2$. There is a finite map $S_B\to C\times Y$ of degree $4$ such that $S_B\to C$ is a Kodaira
fibration with fibre genus $7$, $S_B\to Y$ is a Kodaira fibration with fibre genus $13$, and
$\sigma(S_B)=8$.
\item Let $X$ be the curve $y^2=x^5-x$ of genus $2$. There are an \'etale double cover $H\to X$, where $H$
has genus $3$, and a double cover $S_C\to H\times H$ such that both projections $S_C\to H$ are Kodaira
fibrations with fibre genus $8$, and $\sigma(S_C)=12$.
\item Let $c_2,c_3\in\C$ be such that the derivative of $f(t)=t^4+c_2t^2-c_3t$ has three distinct roots
at which $f$ takes three distinct values, for example $(c_2,c_3)=(0,1)$, and let $X$ and $Y$ be the
curves of genus $2$
\[
  X\colon\ v^2=4(u^2+c_2)(2u^2+c_2)^2-4c_3u(10u^2+9c_2)+27c_3^2,\qquad
  Y\colon\ \eta^2=s^2(s^2+2c_2)^2-4c_3^2 .
\]
There is a finite map $S_D\to X\times Y$ of degree $4$ such that $S_D\to X$ is a Kodaira fibration with
fibre genus $8$, and $\sigma(S_D)=4$.
\end{enumerate}
\end{theorem}

The surfaces are described explicitly in Sections~\ref{sec:A}--\ref{sec:D}; their
invariants are collected in Table~\ref{tab:inv}. In (C) the curve $H$ is isomorphic to $v^2=t^8-1$
(Remark~\ref{rem:H}). In (D) the curves $X$ and $Y$ are quotients of the curve of genus $4$ formed by the
ordered quadruples of roots of the equations $f(t)=z$, on which the symmetric group $\mathfrak S_4$ acts
(Section~\ref{sec:D}); for $f=t^4-t$ they are $v^2=16u^6-40u^3+27$ and $\eta^2=s^6-4$. For $S_D$
only the projection to $X$ is a Kodaira fibration: the map $S_D\to Y$ is not a submersion
(Proposition~\ref{prop:invX}).

\begin{table}[ht]
\centering
\begin{tabular}{@{}lcccccc@{}}
\toprule
 & (fibre genus, base genus) & $\sigma$ & $e$ & $K^2$ & $\chi(\mathcal O)$ & $K^2/e$\\
\midrule
$S_A$ & $(13,2)$ and $(13,2)$ & $8$ & $48$ & $120$ & $14$ & $2.5$\\
$S_B$ & $(7,3)$ and $(13,2)$ & $8$ & $48$ & $120$ & $14$ & $2.5$\\
$S_C$ & $(8,3)$ and $(8,3)$ & $12$ & $56$ & $148$ & $17$ & $37/14$\\
$S_D$ & $(8,2)$ & $4$ & $28$ & $68$ & $8$ & $17/7$\\
\bottomrule
\end{tabular}
\medskip
\caption{The Kodaira fibrations and the numerical invariants of the surfaces of
Theorem~\ref{thm:main}. For $S_D$ the projection to $Y$ is not a Kodaira fibration.}\label{tab:inv}
\end{table}

\begin{corollary}\label{cor:geo}
For each $(g,h)\in\{(8,2),\,(7,3),\,(8,3),\,(13,2)\}$ there is a $\Sigma_g$-bundle over $\Sigma_h$ with positive
signature; it can be taken to be holomorphic.
\end{corollary}

To put this into context: the signature of a $\Sigma_g$-bundle over $\Sigma_h$ vanishes if $g\le 2$ or
$h\le 1$ (see the introduction of \cite{BK}), so \eqref{eq:BK} leaves $19$ pairs undecided, namely $(g,2)$ with $3\le g\le 14$, $(g,3)$ with
$3\le g\le 8$, and $(3,4)$. As observed in \cite{BK}, the pair $(3,2)$ is excluded by the
inequality $3|\sigma|\le|e|$ of Hamenst\"adt's preprint \cite{Ham}. To our knowledge no surface bundle with non-zero signature had
been exhibited for any of the other $18$ pairs before \cite{Pir}; see Section~\ref{sec:geo}.
Corollary~\ref{cor:geo} settles four of them; in particular, the smallest fibre genus for which such a
bundle is known drops from $11$ \cite{Pir} to $8$ over a base of genus $2$, and from $9$ to $7$ over a
base of genus $3$.

\begin{remark}[The pair $(11,2)$]\label{rem:11}
The surface of \cite[Theorem~1]{Pir} is a $\Sigma_{11}$-bundle over $\Sigma_2$ with signature $4$, so it
settles a fifth pair of the list above, $(11,2)$; this is not mentioned in \cite{Pir}. Two consequences in
the terminology of \cite{BK}: the minimal genus $m_{11}$ of a surface representing a generator of
$H_2(\mathcal M_{11};\Z)$ modulo torsion, for which \cite{BK} gives $m_{11}\in\{2,3\}$, equals $2$; and the
question of \cite[Remark~14]{BK}, whether there is an obstruction to the existence of a holomorphic
surface bundle with $\sigma=4$, has a negative answer. As a precaution, because the repository record of \cite{Pir} states that it has not been checked by
a human, we include a complete proof of the existence statement that is used here
(Proposition~\ref{prop:diag}), and the ancillary script verifies it independently. Among our own
examples, $S_D$ is a $\Sigma_8$-bundle over $\Sigma_2$ with signature $4$, so $m_8=2$ as well, where the
results of \cite{BK} give $2\le m_8\le4$; the surfaces $S_A$, $S_B$, $S_C$ have $\sigma=8$ and $12$ and
say nothing about the numbers $m_g$.
\end{remark}

\subsection{Method and relation to earlier work}
Let $X$ and $Y$ be curves and let $D\subset X\times Y$ be a smooth curve which is \'etale over both
factors, for example a disjoint union of graphs of \'etale maps $X\to Y$. A double cover of $X\times Y$
branched over $D$ exists only if the class of $D$ is divisible by $2$, which is rarely the case. In the
constructions of \cite{Ati,Kod} and in the tautological construction of \cite[Section~4]{CR} one
therefore first pulls $D$ back along an \'etale cover of one factor, the base; the minimal such base
change is determined in \cite[Corollary~3.10]{LLR}. Pirruccello's surface is of a different kind: it is a
double cover of an \'etale $(\Z/2)^2$-cover of $X\times X$ which is not a product of covers of the
factors, and the reason why the preimage of the diagonal is divisible by $2$ on it is a cup-product
identity in $H^2(X\times X;\F)$.

We isolate this mechanism in general (Proposition~\ref{prop:crit}): if $L\subset H^1(X\times Y;\F)$ is a
subspace such that the class of $D$ modulo $2$ lies in $L\cup H^1(X\times Y;\F)$, then the preimage of $D$
is divisible by $2$ on the \'etale $(\Z/2)^{\dim L}$-cover of $X\times Y$ defined by $L$. The genera and
the signature of the resulting double cover are given in Proposition~\ref{prop:inv}; they depend on the
dimensions of the two projections of $L$. We then apply the criterion to configurations $D$ from
\cite{CR,LLR}, with subspaces $L$ which are not pulled back from one factor. In cases (A) and (B), as
for the diagonal and for the Atiyah--Kodaira configuration in Section~\ref{sec:model}, $L$ is spanned by
\emph{mixed} classes, i.e.\ classes which are not pulled back from either factor; we then call $Z$ a
mixed cover. In case (C) the space $L$ is spanned by one class from each factor, and $Z=H\times H$ is a
product of two \'etale double covers. Table~\ref{tab:compare} compares the outcome with the base
pull-backs of
\cite{LLR}: the signature and the genus of the base drop, while the fibre genus of the fibration
with the smaller fibres does not improve. In case (B) our surface is the quotient of a surface of
the type of \cite[Example~6.9]{LLR} by a free involution (Remark~\ref{rem:B}).

\begin{table}[ht]
\centering
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
configuration & base pull-back \cite[Table~3]{LLR} & this paper & \\
\midrule
$g=3$, free involution $\tau$; $\Delta+\Gamma_\tau$ & Ex.~6.2: $16$; $(6,9)$, $(21,3)$ & $8$; $(11,3)$, $(11,3)$ &
Prop.~\ref{prop:AK}\\
$g=2$, $s$ free of order $6$; $\Delta+\Gamma_s$ & Ex.~6.3: $32$; $(4,17)$, $(49,2)$ & $8$; $(13,2)$, $(13,2)$ &
Thm.~\ref{thm:main}(A)\\
$g=3$, $D_4$; four graphs & Ex.~6.9: $16$; $(7,5)$, $(13,3)$ & $8$; $(7,3)$, $(13,2)$ &
Thm.~\ref{thm:main}(B)\\
$g=2$, $\mathrm{SL}(2,3)$; three graphs & Ex.~6.5: $48$; $(7,10)$, $(55,2)$ & $12$; $(8,3)$, $(8,3)$ &
Thm.~\ref{thm:main}(C)\\
\bottomrule
\end{tabular}
\medskip
\caption{Signature and (fibre genus, base genus) of the two fibrations. In the last row \cite{LLR} use a
triple cover and we use a double cover. In the third row our branch curve lives on a quotient $C\times Y$
of $C\times C$ (Remark~\ref{rem:B}).}\label{tab:compare}
\end{table}

The surface $S_D$ is of a different kind. Its branch curve $D\subset X\times Y$ is \'etale over $X$ but
not over $Y$: it is the image of a curve $W$ of genus $4$ which is an \'etale triple cover of $X$ and a
double cover of $Y$ with two branch points. Neither the criterion nor the formulas for the fibration
over $X$ need the second projection to be \'etale (Proposition~\ref{prop:invX}), and such curves are more
flexible: the fibre genus involves the degree $k_X$ of $D\to X$, while the signature is $-2^{r-1}D^2$.
The cover $Z$ is again mixed. As far as we know, branch curves of this kind have not been combined with
mixed covers before. The map $S_D\to X\times Y$ is not a double Kodaira fibration in the sense of
\cite{CR}, because the projection to $Y$ is not smooth.

The curves $X$ and $Y$ which carry the branch curves are hyperelliptic in all four cases, and the
classes of the branch curves are computed with the classical description of the $2$-torsion of a
hyperelliptic Jacobian by subsets of the branch points (Lemma~\ref{lem:hyp}). In this model each proof is
a finite check which can be done by hand.

\subsection{Status of the proofs}
All statements of Sections~\ref{sec:constr}--\ref{sec:D} are proved in the text. In addition, the
cohomological input of every example was verified by computer in ways which do not use
Lemma~\ref{lem:hyp}; see Section~\ref{sec:machine} and the ancillary file \texttt{anc/verify\_examples.py}.
This paper was produced with an AI system; the statement before the references says precisely how, and
what has and has not been checked by a human.

\subsection{Organisation}
Section~\ref{sec:constr} contains the criterion and the formulas for the invariants.
Section~\ref{sec:model} treats two model cases, the diagonal and the Atiyah--Kodaira configuration.
Section~\ref{sec:hyp} recalls the $2$-torsion of hyperelliptic curves. Sections~\ref{sec:A}--\ref{sec:D}
prove the four parts of Theorem~\ref{thm:main}. Section~\ref{sec:geo} discusses the
geography of surface bundles and some questions, and Section~\ref{sec:machine} describes the computer
verification.

\section{Double covers of \'etale covers of a product}\label{sec:constr}

\subsection{Conventions}\label{ss:conv}
Unless coefficients are indicated, homology and cohomology have coefficients in $\F=\Z/2$. For a curve
$X$ we write $\pair{\ }{\ }$ for the intersection form on $H_1(X)$; it is alternating and non-degenerate.
For $u\in H_1(X)$ let $u\fl:=\pair{u}{\,\cdot\,}\in H^1(X)=\Hom(H_1(X),\F)$. The map $u\mapsto u\fl$ is
an isomorphism, $u\fl$ is the Poincar\'e dual of $u$, and
\begin{equation}\label{eq:cupX}
  u\fl\cup v\fl=\pair uv\,P_X ,
\end{equation}
where $P_X$ is the generator of $H^2(X)$.

If $q\colon C\to Y$ is a finite map of curves, $q_*\colon H_1(C)\to H_1(Y)$ is the push-forward and
$q^!\colon H_1(Y)\to H_1(C)$ the transfer (preimage of cycles). They satisfy
$\pair{q^!y}{c}=\pair{y}{q_*c}$ and $q_*q^!=\deg q$; if $q$ is the quotient by a group $\Gamma$ acting
freely, then $q^!q_*=\sum_{\gamma\in\Gamma}\gamma_*$.

For curves $X$, $Y$ the K\"unneth formula gives $H^1(X\times Y)=H^1(X)\oplus H^1(Y)$, whose elements we
write $a\times 1+1\times a'$, and
\[
  H^2(X\times Y)=\F\,(P_X\times 1)\ \oplus\ H^1(X)\otimes H^1(Y)\ \oplus\ \F\,(1\times P_Y).
\]
We write $a\times a'$ for $a\otimes a'$ and regard the elements of the middle summand as bilinear forms
on $H_1(X)\times H_1(Y)$: the value of $a\times a'$ on the class of a torus $\gamma\times\delta$ is
$a(\gamma)a'(\delta)$. Since signs do not matter,
\begin{equation}\label{eq:cup}
  (a\times 1+1\times a')\cup(b\times 1+1\times b')
  =(a\cup b)\times 1+a\times b'+b\times a'+1\times(a'\cup b').
\end{equation}

Let $M$ be a connected manifold and $L\subset H^1(M)=\Hom(\pi_1(M),\F)$ a subspace of finite dimension
$r$. We denote by $M_L\to M$ the connected covering whose fundamental group is $\bigcap_{\ell\in L}\ker\ell$.

\begin{lemma}\label{lem:covers}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $M_L\to M$ is a Galois covering of degree $2^r$ with group $\Hom(L,\F)\cong(\Z/2)^r$, and every
$\ell\in L$ pulls back to zero on $M_L$.
\item If $L'\subset L$, then $M_L\to M$ factors through $M_{L'}\to M$.
\item Let $j\colon N\to M$ be a map from a connected manifold and let $L|_N=j^*L\subset H^1(N)$. Then
$N\times_M M_L$ has $2^{\,r-\dim L|_N}$ connected components, and each of them is isomorphic to
$N_{L|_N}$ as a covering of $N$.
\end{enumerate}
\end{lemma}

\begin{proof}
The homomorphism $\pi_1(M)\to\Hom(L,\F)$, $\gamma\mapsto(\ell\mapsto\ell(\gamma))$, is surjective with
kernel $\pi_1(M_L)$; this gives (i) and (ii). For (iii), the covering $N\times_MM_L\to N$ has monodromy
$\pi_1(N)\to\pi_1(M)\to\Hom(L,\F)$. Its image is the annihilator of $\ker(L\to L|_N)$, of order
$2^{\dim L|_N}$, and its kernel is $\bigcap_{\ell\in L|_N}\ker\ell$.
\end{proof}

\subsection{Double \'etale curves}
The following terminology is modelled on the double \'etale Kodaira fibrations of
\cite[Definition~2.1]{CR}.

\begin{definition}
Let $X$, $Y$ be curves of genus $g_X,g_Y\ge2$. A \emph{double \'etale curve} in $X\times Y$ is a non-empty
smooth, possibly disconnected, curve $D\subset X\times Y$ such that both projections $D\to X$ and $D\to Y$
are \'etale. We write $k_X$ and $k_Y$ for their degrees, so that $D$ meets $\{x\}\times Y$ in $k_X$ points
and $X\times\{y\}$ in $k_Y$ points.
\end{definition}

If $\varphi_1,\dots,\varphi_m\colon X\to Y$ are \'etale maps of degree $d$ whose graphs $\Gamma_{\varphi_i}$
are pairwise disjoint, then $D=\Gamma_{\varphi_1}\sqcup\dots\sqcup\Gamma_{\varphi_m}$ is a double \'etale
curve with $k_X=m$ and $k_Y=md$. For automorphisms $\varphi,\psi$ of $X$ the graphs $\Gamma_\varphi$ and
$\Gamma_\psi$ are disjoint if and only if $\varphi^{-1}\psi$ has no fixed point.

\begin{lemma}\label{lem:class}
Let $D\subset X\times Y$ be a double \'etale curve.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $k_X(g_X-1)=k_Y(g_Y-1)$, $e(D)=-2k_X(g_X-1)$, $K_{X\times Y}\cdot D=4k_X(g_X-1)$ and
$D^2=-2k_X(g_X-1)$.
\item The class $[D]_2\in H^2(X\times Y)$ of $D$ modulo $2$ is
\[
  [D]_2=k_Y\,(P_X\times 1)+k_X\,(1\times P_Y)+\tau_D ,
\]
where $\tau_D\in H^1(X)\otimes H^1(Y)$ is the bilinear form
$\tau_D(\gamma,\delta)=D\cdot(\gamma\times\delta)$.
\item If $D=\Gamma_{\varphi_1}\sqcup\dots\sqcup\Gamma_{\varphi_m}$ for \'etale maps $\varphi_i\colon X\to Y$,
then $\tau_D(\gamma,\delta)=\sum_i\pair{\varphi_{i*}\gamma}{\delta}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The Riemann--Hurwitz formula for $D\to X$ and for $D\to Y$ gives $e(D)=-2k_X(g_X-1)=-2k_Y(g_Y-1)$.
Numerically $K_{X\times Y}$ is $(2g_X-2)$ times the class of $\{x\}\times Y$ plus $(2g_Y-2)$ times the
class of $X\times\{y\}$, hence $K_{X\times Y}\cdot D=(2g_X-2)k_X+(2g_Y-2)k_Y=4k_X(g_X-1)$, and the
adjunction formula $-e(D)=D^2+K_{X\times Y}\cdot D$ (the components of $D$ are disjoint) gives $D^2$.

(ii) $H_2(X\times Y)$ is spanned by the classes of $X\times\{y\}$, of $\{x\}\times Y$ and of the tori
$\gamma\times\delta$. The class $P_X\times1$ takes the value $1$ on the first and $0$ on the others,
$1\times P_Y$ takes the value $1$ on the second and $0$ on the others, and $[D]_2$ takes the values $k_Y$,
$k_X$ and $D\cdot(\gamma\times\delta)$.

(iii) For cycles $\gamma\subset X$ and $\delta\subset Y$ in general position, $\gamma\times\delta$ meets
$\Gamma_\varphi$ transversally in the points $(x,\varphi(x))$ with $x\in\gamma$ and $\varphi(x)\in\delta$,
and the number of these points is congruent to $\pair{\varphi_*\gamma}{\delta}$ modulo $2$.
\end{proof}

\subsection{The criterion}

\begin{proposition}\label{prop:crit}
Let $D\subset X\times Y$ be a double \'etale curve and let $L\subset H^1(X\times Y)$ be a subspace such
that
\begin{equation}\label{eq:crit}
  [D]_2\in L\cup H^1(X\times Y).
\end{equation}
Let $\pi\colon Z=(X\times Y)_L\to X\times Y$ be the \'etale cover defined by $L$ and $D_Z=\pi^{-1}(D)$.
Then $\mathcal O_Z(D_Z)$ has a square root in $\Pic(Z)$. For every square root, the corresponding
double cover $S\to Z$ branched over $D_Z$ is a smooth connected projective surface.
\end{proposition}

\begin{proof}
Every $\ell\in L$ pulls back to zero on $Z$ (Lemma~\ref{lem:covers}(i)), hence so does every class of
the form $\ell\cup h$. By \eqref{eq:crit} the reduction modulo $2$ of the integral class
$[D_Z]=\pi^*[D]\in H^2(Z;\Z)$ vanishes, so $[D_Z]=2c$ for some $c\in H^2(Z;\Z)$, by the exact sequence
$H^2(Z;\Z)\xrightarrow{2}H^2(Z;\Z)\to H^2(Z;\F)$. The image of $c$ in the complex vector space
$H^2(Z,\mathcal O_Z)$ is annihilated by $2$, hence is zero, so $c=c_1(M_0)$ for a line bundle $M_0$ by the
exponential sequence. Then $\mathcal O_Z(D_Z)\otimes M_0^{-2}$ lies in $\Pic^0(Z)$, which is a complex
torus and therefore a divisible group; so $\mathcal O_Z(D_Z)\otimes M_0^{-2}=N^2$ and $M=M_0\otimes N$ is
a square root. The curve $D_Z$ is smooth because $\pi$ is \'etale, so the double cover defined by $M$ is
smooth; it is connected because $Z$ is connected and $D_Z\ne\emptyset$, and projective because it is
finite over $X\times Y$.
\end{proof}

We call a class $a\times1+1\times a'\in H^1(X\times Y)$ \emph{mixed} if $a\ne0$ and $a'\neq0$. If $L$ is
contained in $H^1(X)\times 1$, then $Z=X_L\times Y$ is a base change, as in \cite{CR,LLR}. In general $Z$
is not a product: it is an isotrivial fibre bundle over an \'etale cover of $X$ whose fibre is an \'etale
cover of $Y$ (see the proof of Proposition~\ref{prop:inv}). We do not discuss whether condition
\eqref{eq:crit} is necessary for $\pi^{-1}(D)$ to be divisible by $2$.

\subsection{Invariants}
For a subspace $L\subset H^1(X\times Y)=H^1(X)\oplus H^1(Y)$ we write $L_X$, $L_Y$ for its images in
$H^1(X)$, $H^1(Y)$, and
\[
  r=\dim L,\qquad \rho_X=\dim L_X,\qquad \rho_Y=\dim L_Y .
\]

\begin{proposition}\label{prop:inv}
In the situation of Proposition~\ref{prop:crit}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\sigma(S)=2^rk_X(g_X-1)$, \ $e(S)=2^{r+1}(g_X-1)\bigl(4(g_Y-1)+k_X\bigr)$ and
$K_S^2=2^r(g_X-1)\bigl(16(g_Y-1)+7k_X\bigr)$.
\item Let $X'\to X$ be the \'etale cover of degree $2^{\,r-\rho_Y}$ defined by $L\cap(H^1(X)\times1)$.
The composition $S\to Z\to X\times Y\to X$ factors through a Kodaira fibration $f_X\colon S\to X'$ with
\[
  \text{base genus }\;1+2^{\,r-\rho_Y}(g_X-1),\qquad
  \text{fibre genus }\;1+2^{\,\rho_Y+1}(g_Y-1)+2^{\,\rho_Y-1}k_X .
\]
Each fibre of $f_X$ is a double cover, branched in $2^{\rho_Y}k_X$ points, of the \'etale cover
$Y_{L_Y}$ of $Y$.
\item The same holds with the roles of $X$ and $Y$ exchanged. In particular $S\to X'\times Y'$ is a
double Kodaira fibration in the sense of \cite[Definition~2.1]{CR}.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Put $N=2^r$. Since $\pi$ is \'etale of degree $N$, Lemma~\ref{lem:class}(i) gives
$e(Z)=4N(g_X-1)(g_Y-1)$, $K_Z^2=8N(g_X-1)(g_Y-1)$, $e(D_Z)=-2Nk_X(g_X-1)$,
$K_Z\cdot D_Z=4Nk_X(g_X-1)$ and $D_Z^2=-2Nk_X(g_X-1)$. For the double cover $\phi\colon S\to Z$ we have
$e(S)=2e(Z)-e(D_Z)$, and $K_S$ is numerically equivalent to $\phi^*(K_Z+\frac12D_Z)$ by the Hurwitz
formula, so $K_S^2=2K_Z^2+2K_Z\cdot D_Z+\frac12D_Z^2$. This gives the formulas for $e(S)$ and $K_S^2$, and
$\sigma(S)=\frac13(K_S^2-2e(S))$ by the signature theorem. For these standard facts about double covers
and about the signature of a compact complex surface see for instance \cite{BHPV}.

(ii) Let $L^0=L\cap(H^1(X)\times1)$; it is the kernel of the projection $L\to L_Y$, so
$\dim L^0=r-\rho_Y$, and $(X\times Y)_{L^0}=X'\times Y$. By Lemma~\ref{lem:covers}(ii), $\pi$ factors
through an \'etale map $Z\to X'\times Y$; let $p\colon Z\to X'$ be its composition with the projection.
For $x\in X$ the restriction of $L$ to $\{x\}\times Y$ is $L_Y$, so by Lemma~\ref{lem:covers}(iii) the
curve $\pi^{-1}(\{x\}\times Y)$ has $2^{\,r-\rho_Y}$ connected components, each isomorphic to $Y_{L_Y}$
over $Y$. It is the disjoint union of the fibres of $p$ over the $2^{\,r-\rho_Y}$ points of $X'$ above
$x$, which are non-empty. Hence every fibre of $p$ is connected and is a copy of $Y_{L_Y}$, a curve of
genus $1+2^{\rho_Y}(g_Y-1)$.

The curve $D_Z$ is \'etale over $X'$, because it is \'etale over $X$ and $X'\to X$ is \'etale. A fibre of
$p$ meets $D_Z$ in the preimage, under $Y_{L_Y}\to Y$, of the $k_X$ points of $D\cap(\{x\}\times Y)$, that
is, in $2^{\rho_Y}k_X$ points. Near a point of $D_Z$ there are local coordinates $(x,y)$ on $Z$ in which
$p$ is $(x,y)\mapsto x$ and $D_Z$ is $\{y=h(x)\}$; then $S$ is locally $\{w^2=y-h(x)\}$ with coordinates
$(x,w)$. Hence $f_X=p\circ\phi$ is a submersion, and its fibre over $x'$ is the double cover of
$p^{-1}(x')$ branched in the $2^{\rho_Y}k_X\ge 1$ points of $D_Z\cap p^{-1}(x')$. This double cover is
connected, and its genus is given by the Riemann--Hurwitz formula. Finally $f_X$ is not isotrivial: an
isotrivial submersion with fibres of genus at least $2$ is a holomorphic fibre bundle with finite
structure group by the theorem of Fischer and Grauert \cite{FG}, so it becomes a product
after a finite \'etale base change, and then $\sigma(S)=0$ because the signature is multiplicative in
finite \'etale covers; but $\sigma(S)>0$ by (i).

(iii) follows by symmetry.
\end{proof}

\subsection{Curves which are \'etale over one factor}\label{ss:single}
The branch curve of the surface $S_D$ is \'etale over $X$ but not over $Y$. For such curves the criterion
and the statements about the fibration over $X$ remain true.

\begin{proposition}\label{prop:invX}
Let $X$, $Y$ be curves of genus $g_X,g_Y\ge2$ and let $D\subset X\times Y$ be a non-empty smooth curve
such that the projection $D\to X$ is \'etale. Let $k_X$ be the degree of $D\to X$ and let
$k_Y=D\cdot(X\times\{y\})$ be the degree of $D\to Y$. Assume that $k_Y>0$, that is, that $D$ is not a
union of curves $X\times\{y\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $e(D)=-2k_X(g_X-1)$ and $D^2=-2k_Y(g_Y-1)$, and the formula of Lemma~\ref{lem:class}\textup{(ii)}
holds for $[D]_2$.
\item Proposition~\ref{prop:crit} holds for $D$.
\item In the situation of Proposition~\ref{prop:crit},
\[
  \sigma(S)=2^rk_Y(g_Y-1),\qquad e(S)=2^{r+1}(g_X-1)\bigl(4(g_Y-1)+k_X\bigr),
\]
and Proposition~\ref{prop:inv}\textup{(ii)} holds: $f_X\colon S\to X'$ is a Kodaira fibration with base
genus $1+2^{\,r-\rho_Y}(g_X-1)$ and fibre genus $1+2^{\,\rho_Y+1}(g_Y-1)+2^{\,\rho_Y-1}k_X$.
\item If $D\to Y$ is not \'etale, then the composition $S\to Z\to X\times Y\to Y$ is not a submersion.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The value of $e(D)$ is given by the Riemann--Hurwitz formula for the projection to $X$. As in the
proof of Lemma~\ref{lem:class}(i) we have
\[
  K_{X\times Y}\cdot D=2k_X(g_X-1)+2k_Y(g_Y-1),
\]
and the adjunction formula gives $D^2=-e(D)-K_{X\times Y}\cdot D$. The proof of
Lemma~\ref{lem:class}(ii) did not use that the projections of $D$ are \'etale.

(ii) The proof of Proposition~\ref{prop:crit} only used that $D$ is smooth.

(iii) With $N=2^r$ we now have $e(D_Z)=-2Nk_X(g_X-1)$,
$K_Z\cdot D_Z=2N\bigl(k_X(g_X-1)+k_Y(g_Y-1)\bigr)$ and $D_Z^2=-2Nk_Y(g_Y-1)$. The formulas
$e(S)=2e(Z)-e(D_Z)$ and $K_S^2=2K_Z^2+2K_Z\cdot D_Z+\frac12D_Z^2$ from the proof of
Proposition~\ref{prop:inv}(i) give the stated value of $e(S)$ and
$K_S^2=N\bigl(16(g_X-1)(g_Y-1)+4k_X(g_X-1)+3k_Y(g_Y-1)\bigr)$, hence
$\sigma(S)=\frac13(K_S^2-2e(S))=Nk_Y(g_Y-1)$. The proof of Proposition~\ref{prop:inv}(ii) only used that
$D$ is \'etale over $X$ and that $\sigma(S)>0$, which holds here because $k_Y>0$. (The assumption
$k_Y>0$ is needed: for a union $D$ of curves $X\times\{y\}$ one gets $\sigma(S)=0$, and $f_X$ is
isotrivial.)

(iv) Let $(x_0,y_0)\in D$ be a point at which $D\to Y$ is not \'etale, and choose local coordinates $x$ on
$X$ at $x_0$ and $y$ on $Y$ at $y_0$. Since $D\to X$ is \'etale, $D$ is given near $(x_0,y_0)$ by an
equation $y=h(x)$, and $h'(x_0)=0$. The functions $x$, $y$ are also local coordinates on $Z$ at a point
above $(x_0,y_0)$, and there $S$ is $\{w^2=y-h(x)\}$ with local coordinates $(x,w)$. In these coordinates
the map to $Y$ is $(x,w)\mapsto w^2+h(x)$, and its differential vanishes at the point $(x_0,0)$.
\end{proof}

\section{Two model cases}\label{sec:model}

\subsection{A symplectic identity}

\begin{lemma}\label{lem:sympl}
Let $X$ be a curve of genus $g$, let $\psi$ be a linear automorphism of $H_1(X)$ preserving the
intersection form, and let $e_1,f_1,\dots,e_g,f_g$ be a symplectic basis of $H_1(X)$, i.e.\
$\pair{e_i}{f_j}=\delta_{ij}$ and $\pair{e_i}{e_j}=\pair{f_i}{f_j}=0$. Put
\[
  w_i=e_i\fl\times1+1\times(\psi^{-1}e_i)\fl,\qquad z_i=f_i\fl\times1+1\times(\psi^{-1}f_i)\fl
  \qquad\text{in }H^1(X\times X).
\]
Then
\[
  \sum_{i=1}^gw_i\cup z_i=g\,(P_X\times1+1\times P_X)+\tau_\psi,\qquad\text{where }\
  \tau_\psi(\gamma,\delta)=\pair{\gamma}{\psi\delta}.
\]
\end{lemma}

\begin{proof}
By \eqref{eq:cup} and \eqref{eq:cupX},
\[
 w_i\cup z_i=\pair{e_i}{f_i}\,P_X\times1+e_i\fl\times(\psi^{-1}f_i)\fl+f_i\fl\times(\psi^{-1}e_i)\fl
+\pair{\psi^{-1}e_i}{\psi^{-1}f_i}\,1\times P_X ,
\]
and both pairings equal $1$. The sum of the middle terms over $i$ is the bilinear form
\[
  (\gamma,\delta)\longmapsto\sum_i\bigl(\pair{e_i}{\gamma}\pair{f_i}{\psi\delta}
  +\pair{f_i}{\gamma}\pair{e_i}{\psi\delta}\bigr)=\pair{\gamma}{\psi\delta},
\]
where we used $\pair{\psi^{-1}u}{\delta}=\pair{u}{\psi\delta}$ and the expansion of the intersection
form in a symplectic basis.
\end{proof}

\subsection{The diagonal}
The following is Pirruccello's construction \cite[Theorems~1 and~2]{Pir}. We include the verification in
the present language because it is the prototype of everything that follows, and because the case
$g=2$ is used in Remark~\ref{rem:11}.

\begin{proposition}[Pirruccello]\label{prop:diag}
Let $X$ be a curve of genus $g\ge2$ with a symplectic basis $e_1,f_1,\dots,e_g,f_g$ of $H_1(X)$, and let
$\Delta\subset X\times X$ be the diagonal. Let $L\subset H^1(X\times X)$ be the span of
\[
\begin{aligned}
 &e_i\fl\times1+1\times e_i\fl\quad(1\le i\le g) &&\text{if $g$ is odd},\\
 &e_1\fl\times1+1\times e_2\fl,\quad e_2\fl\times1+1\times(e_1+e_2)\fl,\quad
  e_i\fl\times1+1\times e_i\fl\quad(3\le i\le g) &&\text{if $g$ is even}.
\end{aligned}
\]
Then $[\Delta]_2\in L\cup H^1(X\times X)$, with $r=\rho_X=\rho_Y=g$. Consequently there is a surface $S$
with a finite map $S\to X\times X$ of degree $2^{g+1}$, branched over $\Delta$, such that both projections
$S\to X$ are Kodaira fibrations with fibre genus $1+2^{g+1}(g-1)+2^{g-1}$, and $\sigma(S)=2^g(g-1)$. For
$g=2$: fibre genus $11$, $\sigma(S)=4$, $e(S)=40$ and $K_S^2=92$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:class}, $[\Delta]_2=P_X\times1+1\times P_X+\tau_{\id}$ with
$\tau_{\id}(\gamma,\delta)=\pair\gamma\delta$, that is,
$\tau_{\id}=\sum_i(e_i\fl\times f_i\fl+f_i\fl\times e_i\fl)$. Put
$t_i=P_X\times1+1\times P_X+e_i\fl\times f_i\fl+f_i\fl\times e_i\fl$. By \eqref{eq:cup},
$(e_i\fl\times1+1\times e_i\fl)\cup(f_i\fl\times1+1\times f_i\fl)=t_i$. If $g$ is odd, the sum of the $t_i$
is $[\Delta]_2$ (this is Lemma~\ref{lem:sympl} with $\psi=\id$). If $g$ is even, put
\[
 w_1=e_1\fl\times1+1\times e_2\fl,\quad z_1=(f_1+f_2)\fl\times1+1\times f_1\fl,\quad
 w_2=e_2\fl\times1+1\times(e_1+e_2)\fl,\quad z_2=f_1\fl\times1+1\times f_2\fl .
\]
Then, by \eqref{eq:cup} and \eqref{eq:cupX},
\[
\begin{aligned}
 w_1\cup z_1&=P_X\times1+e_1\fl\times f_1\fl+(f_1+f_2)\fl\times e_2\fl,\\
 w_2\cup z_2&=e_2\fl\times f_2\fl+f_1\fl\times(e_1+e_2)\fl+1\times P_X ,
\end{aligned}
\]
so $w_1\cup z_1+w_2\cup z_2=t_1+t_2+(P_X\times 1+1\times P_X)$, and therefore
$w_1\cup z_1+w_2\cup z_2+\sum_{i\ge3}t_i=[\Delta]_2+(g-1)(P_X\times1+1\times P_X)+(P_X\times1+1\times P_X)
=[\Delta]_2$, because $g$ is even. In both cases the two projections of $L$ have dimension $g$, and the
remaining assertions follow from Propositions~\ref{prop:crit} and~\ref{prop:inv} with $k_X=k_Y=1$.
\end{proof}

\subsection{The Atiyah--Kodaira configuration}
Let $C$ be a curve with a fixed-point-free involution $\tau$. The curve
$D=\Delta\sqcup\Gamma_\tau\subset C\times C$ is the branch configuration of the original examples of
\cite{Ati,Kod}; there, and in \cite[Example~6.2]{LLR}, a double cover branched over $D$ is obtained after
an \'etale base change.

\begin{proposition}\label{prop:AK}
Let $C$ be a curve of genus $2h-1$, $h\ge2$, with a fixed-point-free involution $\tau$, let
$q\colon C\to Y=C/\tau$ be the quotient, and let $D=\Delta\sqcup\Gamma_\tau\subset C\times C$. Let
$c_1,d_1,\dots,c_h,d_h$ be a symplectic basis of $H_1(Y)$ such that $c_h\fl$ is the class
of the double cover $q$, and put $a_i=q^!c_i$, $b_i=q^!d_i$ for $1\le i\le h-1$. Then
\[
  [D]_2=\sum_{i=1}^{h-1}(a_i\fl\times1+1\times a_i\fl)\cup(b_i\fl\times1+1\times b_i\fl),
\]
so the criterion \eqref{eq:crit} holds for $L=\langle a_i\fl\times1+1\times a_i\fl:1\le i\le h-1\rangle$,
with $r=\rho_X=\rho_Y=h-1$. Consequently there is a surface $S$ with a finite map $S\to C\times C$ of
degree $2^{h}$ such that both projections $S\to C$ are Kodaira fibrations with fibre genus
$1+2^{h+1}(h-1)+2^{h-1}$, and $\sigma(S)=2^{h+1}(h-1)$. For $h=2$ the curve $C$ has genus $3$, the
degree is $4$, the fibre genus is $11$ and $\sigma(S)=8$.
\end{proposition}

\begin{proof}
Here $k_X=k_Y=2$, so $[D]_2=\tau_D$ and, by Lemma~\ref{lem:class}(iii) and Section~\ref{ss:conv},
\[
  \tau_D(\gamma,\delta)=\pair{\gamma}{\delta}+\pair{\tau_*\gamma}{\delta}
  =\pair{q^!q_*\gamma}{\delta}=\pair{q_*\gamma}{q_*\delta}_Y .
\]
The image of $q_*$ is the kernel of the class $c_h\fl$ of the cover, i.e.\ the span of
$c_1,d_1,\dots,c_{h-1},d_{h-1},c_h$. For $y,y'$ in this span,
$\pair{y}{y'}=\sum_{i<h}(\pair{c_i}{y}\pair{d_i}{y'}+\pair{d_i}{y}\pair{c_i}{y'})$, because
$\pair{c_h}{y}=\pair{c_h}{y'}=0$. With $y=q_*\gamma$, $y'=q_*\delta$ and
$\pair{c_i}{q_*\gamma}=\pair{a_i}{\gamma}$ this gives
$\tau_D=\sum_{i<h}(a_i\fl\times b_i\fl+b_i\fl\times a_i\fl)$. Moreover
$\pair{a_i}{b_i}=\pair{c_i}{q_*q^!d_i}=0$ since $q_*q^!=2$, so
$(a_i\fl\times1+1\times a_i\fl)\cup(b_i\fl\times1+1\times b_i\fl)=a_i\fl\times b_i\fl+b_i\fl\times a_i\fl$
by \eqref{eq:cup}. This proves the displayed formula. The kernel of $q^!$ is the orthogonal complement
of $\im q_*$, which is spanned by $c_h$; hence $a_1,\dots,a_{h-1}$ are linearly independent and
$r=\rho_X=\rho_Y=h-1$. The rest follows from Propositions~\ref{prop:crit} and~\ref{prop:inv} with
$g_X=g_Y=2h-1$ and $k_X=k_Y=2$.
\end{proof}

For $h=2$ the base change of \cite[Example~6.2]{LLR} has degree $4$ and gives $\sigma=16$, with
fibrations of type (fibre genus, base genus) $=(6,9)$ and $(21,3)$; the \'etale cover
defined by the mixed class of Proposition~\ref{prop:AK} has degree $2$ and gives $\sigma=8$ and two
fibrations of type $(11,3)$.

\section{The mod \texorpdfstring{$2$}{2} homology of a hyperelliptic curve}\label{sec:hyp}

Let $C$ be a hyperelliptic curve of genus $g\ge2$, with hyperelliptic involution $\iota$, quotient map
$\pi\colon C\to\PP^1$ and branch set $B\subset\PP^1$, $|B|=2g+2$. For $p\in B$ let $w_p\in C$ be the
point above $p$. Let $\EE(B)$ be the set of subsets of $B$ of even cardinality, modulo the
identification of a subset with its complement. With the symmetric difference $\triangle$ as addition,
$\EE(B)$ is an $\F$-vector space of dimension $2g$. The following description of $H_1(C)$ is
classical; see \cite[Chapter~IIIa, Corollary~2.11]{Mum} and \cite[Section~5.2]{Dol} for the
corresponding statements about the $2$-torsion of the Jacobian and the Weil pairing. We give a proof
for the convenience of the reader, since we need the behaviour under maps.

\begin{lemma}\label{lem:hyp}
There is a unique isomorphism $\EE(B)\to H_1(C)$, $S\mapsto\eps_S$, such that for every simple arc
$\alpha\subset\PP^1$ which joins two points $p\ne p'$ of $B$ and meets $B$ only in its end points,
$\eps_{\{p,p'\}}$ is the class of the simple closed curve $\pi^{-1}(\alpha)$. Moreover:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\pair{\eps_S}{\eps_T}=|S\cap T|\bmod 2$.
\item If $\psi\in\Aut(C)$ induces $\ol\psi\in\Aut(\PP^1)$, then $\psi_*\eps_S=\eps_{\ol\psi(S)}$.
\item Let $C'$ be a hyperelliptic curve of genus at least $2$ with quotient map $\pi'$ and branch set
$B'$, and let $q\colon C\to C'$ and $\ol q\colon\PP^1\to\PP^1$ be finite maps with $\pi'q=\ol q\pi$. Then
$\ol q(B)\subset B'$ and $q_*\eps_S=\eps'_{\ol q_*S}$, where $\ol q_*S\subset B'$ is the set of points
with an odd number of preimages in $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\Lambda=H_1(C;\Z)$ and let $J=H^0(K_C)^*/\Lambda$ be the Jacobian, identified with $\Pic^0(C)$ by
the Abel--Jacobi map. Then $\lambda\mapsto\frac12\lambda$ induces an isomorphism
$\kappa\colon H_1(C)=\Lambda/2\Lambda\to J[2]$.

Let $\alpha$ be an arc from $p$ to $p'$ as in the statement and $\tilde\alpha$ a lift of $\alpha$, a
path from $w_p$ to $w_{p'}$. Then $\pi^{-1}(\alpha)=\tilde\alpha\cup\iota\tilde\alpha$ is a simple closed
curve, with class $c=[\tilde\alpha-\iota\tilde\alpha]\in\Lambda$. Since $\iota^*\omega=-\omega$ for every
holomorphic $1$-form $\omega$, we get $\int_c\omega=2\int_{\tilde\alpha}\omega$. Hence
$\kappa$ maps the class of $\pi^{-1}(\alpha)$ to the divisor class $d_{p,p'}:=[w_p-w_{p'}]\in\Pic^0(C)[2]$.
In particular this class depends only on $\{p,p'\}$.

Let $\mathfrak h$ be the class of the divisors $\pi^*(\mathrm{pt})$; thus $2w_p\sim\mathfrak h$ for all
$p\in B$. For $S\subset B$ with $|S|=2m$ put $d_S=[\sum_{p\in S}w_p]-m\mathfrak h$. Then
$d_S+d_T=d_{S\triangle T}$ and $d_{\{p,p'\}}=d_{p,p'}$, and $d_B=0$ because $\sum_{p\in B}w_p$ is the
ramification divisor of $\pi$, which is linearly equivalent to $K_C+2\mathfrak h\sim(g+1)\mathfrak h$.
If $d_S=0$ and $S\neq B$, then $m\le g$ and $\sum_{p\in S}w_p\in|m\mathfrak h|$; as
$h^0(m\mathfrak h)=m+1$ for $m\le g$, every divisor in $|m\mathfrak h|$ is the pull-back of a divisor on
$\PP^1$, in which each $w_p$ occurs with even multiplicity, so $S=\emptyset$. Therefore $S\mapsto d_S$ is
an injective homomorphism $\EE(B)\to J[2]$ between groups of order $2^{2g}$, hence an isomorphism, and
$\eps_S:=\kappa^{-1}(d_S)$ has the required property. Uniqueness is clear because the pairs generate
$\EE(B)$.

(i) Both sides are bilinear, so it suffices to consider pairs $S=\{p,p'\}$ and $T$. If $S=T$, both sides
vanish. If $S\cap T=\emptyset$, we can choose disjoint arcs, and the two curves are disjoint. If
$S\cap T=\{p\}$, we choose arcs which meet only at $p$ and leave $p$ in different directions; in a local
coordinate $z$ at $w_p$ with $\pi=z^2$ their preimages are two distinct real lines through $0$, so the
two curves meet in one point, transversally.

(ii) $\psi$ commutes with $\iota$ and maps $\pi^{-1}(\alpha)$ onto $\pi^{-1}(\ol\psi(\alpha))$.

(iii) For $x\in C$ the points $q(\iota x)$ and $q(x)$ have the same image under $\pi'$, so
$q\iota(x)\in\{q(x),\iota'q(x)\}$. The two closed analytic subsets
$\{q\iota=q\}$ and $\{q\iota=\iota'q\}$ cover $C$; the first is not $C$, since otherwise $q$ would
factor through $\pi$ and $C'$ would be rational. Hence $q\iota=\iota'q$, so $q(w_p)$ is a fixed point
of $\iota'$ above $\ol q(p)$, that is, $\ol q(p)\in B'$ and $q(w_p)=w'_{\ol q(p)}$. The isomorphisms
$\kappa$, $\kappa'$ are compatible with $q_*$ on homology and the push-forward of divisor classes, and
the push-forward of $[w_p-w_{p'}]$ is $[w'_{\ol q(p)}-w'_{\ol q(p')}]$; the formula follows by additivity.
\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{thm:main}\textup{(A)}}{1.1(A)}}\label{sec:A}

Let $a\in\C\setminus\{\pm2\}$ and let $X\subset\PP(1,1,3)$ be the curve
\[
  y^2=x_1^6+a\,x_1^3x_2^3+x_2^6=(x_1^3-u\,x_2^3)(x_1^3-u^{-1}x_2^3),\qquad u+u^{-1}=-a .
\]
Since $u\ne\pm1$, the sextic has six distinct roots and $X$ is a curve of genus $2$; in the affine
coordinate $x=x_1/x_2$ it is the curve of Theorem~\ref{thm:main}(A). Let $\zeta=e^{2\pi i/3}$ and
\[
  s\colon X\to X,\qquad s(x_1:x_2:y)=(\zeta x_1:x_2:-y).
\]
Then $s^3$ is the hyperelliptic involution $\iota$, and $s$ has no fixed point: a fixed point satisfies
$(\zeta x_1,x_2,-y)=(\mu x_1,\mu x_2,\mu^3y)$ for some $\mu$, so either $\mu=1$ and $x_1=0$, or $\mu=\zeta$
and $x_2=0$; in both cases $\mu^3=1$, hence $y=0$, which is impossible because the sextic does not vanish
at $(0:1)$ and $(1:0)$. Therefore
\[
  D=\Delta\sqcup\Gamma_s\subset X\times X
\]
is a double \'etale curve with $k_X=k_Y=2$. This is the configuration of \cite[Example~6.3]{LLR}.

Fix $\xi$ with $\xi^3=u$. The branch points of $X\to\PP^1$ are $A_k=\zeta^k\xi$ and
$B_k=\zeta^k\xi^{-1}$, $k\in\Z/3$, and $\ol s(x)=\zeta x$ maps $A_k\mapsto A_{k+1}$, $B_k\mapsto B_{k+1}$.

\begin{lemma}\label{lem:A}
On $H_1(X)$ we have $s_*^3=1$ and $1+s_*+s_*^2=0$. Consequently
$\tau_D(\gamma,\delta)=\pair{\gamma}{s_*\delta}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:hyp}(ii), $s_*\eps_S=\eps_{\ol s(S)}$, and $\ol s^3=\id$. Let $S=\{p,p'\}$. If $p$ and
$p'$ lie in the same orbit of $\ol s$, each point of this orbit lies in exactly two of the sets $S$,
$\ol s(S)$, $\ol s^2(S)$, so their symmetric difference is empty. Otherwise these three sets are
disjoint with union $B$. In both cases $(1+s_*+s_*^2)\eps_S=0$. By Lemma~\ref{lem:class}(iii),
$\tau_D(\gamma,\delta)=\pair{(1+s_*)\gamma}{\delta}=\pair{s_*^2\gamma}{\delta}=\pair{\gamma}{s_*\delta}$,
because $s_*$ preserves the intersection form and $s_*^{-2}=s_*$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(A)}]
Let $e_1,f_1,e_2,f_2$ be a symplectic basis of $H_1(X)$ and let $w_i$, $z_i$ be as in
Lemma~\ref{lem:sympl} with $\psi=s_*$. Since $g=2$ and $k_X=k_Y=2$, Lemmas~\ref{lem:sympl},
\ref{lem:A} and~\ref{lem:class}(ii) give
\[
  w_1\cup z_1+w_2\cup z_2=\tau_{s_*}=\tau_D=[D]_2 .
\]
Thus \eqref{eq:crit} holds for $L=\langle w_1,w_2\rangle$, where $w_i=e_i\fl\times1+1\times(s_*^{-1}e_i)\fl$,
and $r=\rho_X=\rho_Y=2$. Let $S_A$ be a double cover of $Z=(X\times X)_L$ as in
Proposition~\ref{prop:crit}. By Proposition~\ref{prop:inv}, with $g_X=g_Y=2$ and $k_X=2$: the map
$S_A\to X\times X$ has degree $8$, $\sigma(S_A)=8$, $e(S_A)=48$, $K^2=120$, and both projections
$S_A\to X$ are Kodaira fibrations with fibre genus $1+8+4=13$.
\end{proof}

\begin{remark}
The subspace $L$ depends only on the Lagrangian $\Lambda=\langle e_1,e_2\rangle\subset H_1(X)$: it is
$\{u\fl\times1+1\times(s_*^{-1}u)\fl:u\in\Lambda\}$. For the same curve $D$, the base change of
\cite[Example~6.3]{LLR} has degree $16$ and gives $\sigma=32$.
\end{remark}

\section{Proof of Theorem \texorpdfstring{\ref{thm:main}\textup{(B)}}{1.1(B)}}\label{sec:B}

\subsection{The curves}
Let $\lambda\in\C\setminus\{\pm2\}$ and let $C\subset\PP(1,1,4)$ be the curve
\[
  y^2=F(x_1,x_2):=x_1^8+\lambda\,x_1^4x_2^4+x_2^8=(x_1^4-u\,x_2^4)(x_1^4-u^{-1}x_2^4),\qquad u+u^{-1}=-\lambda .
\]
As $u\ne\pm1$, $F$ has eight distinct roots and $C$ is a hyperelliptic curve of genus $3$. Define
\[
  a(x_1:x_2:y)=(x_2:x_1:-y),\qquad b(x_1:x_2:y)=(-i\,x_2:x_1:y).
\]
In the affine coordinates $x=x_1/x_2$ and $y$ these are
$a(x,y)=(1/x,\,-y/x^4)$ and $b(x,y)=(-i/x,\,y/x^4)$.

\begin{lemma}\label{lem:D4}
$a$ and $b$ are involutions of $C$, the composition $ab=a\circ b$ is $(x_1:x_2:y)\mapsto(i\,x_1:x_2:-y)$,
of order $4$, and $a$, $b$ and $ab$ have no fixed points.
\end{lemma}

\begin{proof}
$F$ is invariant under $(x_1,x_2)\mapsto(x_2,x_1)$ and $(x_1,x_2)\mapsto(-ix_2,x_1)$, so $a$ and $b$ map $C$
to itself. Recall that $(x_1:x_2:y)=(\mu x_1:\mu x_2:\mu^4y)$. Clearly $a^2=\id$, and
$b^2(x_1:x_2:y)=(-ix_1:-ix_2:y)=(x_1:x_2:y)$. Further
$ab(x_1:x_2:y)=a(-ix_2:x_1:y)=(x_1:-ix_2:-y)=(ix_1:x_2:-y)$, so $(ab)^2(x_1:x_2:y)=(-x_1:x_2:y)$ and
$(ab)^4=\id$.

A fixed point of $a$ satisfies $x_2=\mu x_1$, $x_1=\mu x_2$, $-y=\mu^4y$; then $\mu^2=1$, so $y=0$ and
$F(x_1,\mu x_1)=(2+\lambda)x_1^8\ne0$, a contradiction. A fixed point of $b$ satisfies $-ix_2=\mu x_1$,
$x_1=\mu x_2$, $y=\mu^4y$; then $\mu^2=-i$, $\mu^4=-1$, so $y=0$ and
$F(\mu x_2,x_2)=(2-\lambda)x_2^8\neq0$, a contradiction. A fixed point of $ab$ satisfies $ix_1=\mu x_1$,
$x_2=\mu x_2$, $-y=\mu^4y$; then $\mu\in\{1,i\}$, so $\mu^4=1$ and $y=0$, and $x_1=0$ or $x_2=0$; but
$F(0,1)=F(1,0)=1$.
\end{proof}

Let $q\colon C\to Y=C/\langle a\rangle$ be the quotient; $Y$ has genus $2$. The functions
\[
  U=x+\frac1x,\qquad W=\frac{y\,(x^2-1)}{x^3}
\]
are invariant under $a$, generate the function field of $Y$, and satisfy
\begin{equation}\label{eq:Y}
  W^2=(U^2-4)(U^4-4U^2+2+\lambda),
\end{equation}
because $(x-1/x)^2=U^2-4$ and $x^4+x^{-4}=U^4-4U^2+2$. So $Y$ is the hyperelliptic curve \eqref{eq:Y},
and $q$ covers the map $\ol q(x)=x+1/x$ of $\PP^1$. By Lemma~\ref{lem:D4} the graphs of $q$ and of
$q\circ b$ are disjoint: $q(p)=q(b(p))$ would mean $b(p)=p$ or $b(p)=a(p)$, i.e.\ $ab(p)=p$. Hence
\[
  D=\Gamma_q\sqcup\Gamma_{q\circ b}\subset C\times Y
\]
is a double \'etale curve with $k_C=2$ and $k_Y=4$.

\subsection{Branch points}
Fix $\xi$ with $\xi^4=u$. The branch points of $C$ are $A_k=i^k\xi$ and $B_k=i^k\xi^{-1}$, $k\in\Z/4$. The
maps induced by $a$, $b$ and $q$ are
\[
  \ol a\colon A_k\leftrightarrow B_{-k},\qquad \ol b\colon A_k\leftrightarrow B_{-k-1},\qquad
  \ol q\colon A_k,\ B_{-k}\longmapsto Q_k:=i^k\xi+i^{-k}\xi^{-1} .
\]
At $x=A_k$ we have $U^4-4U^2+2=x^4+x^{-4}=u+u^{-1}=-\lambda$; so $Q_0,\dots,Q_3$ are the roots of the
quartic factor in \eqref{eq:Y}, and the branch set of $Y$ is $\{Q_0,Q_1,Q_2,Q_3,R_+,R_-\}$ with
$R_\pm=\pm2$. The orbits of $\ol b$ are $O_k=\{A_k,B_{-k-1}\}$, $k\in\Z/4$, and
$\ol q(O_k)=\{Q_k,Q_{k+1}\}$. With the notation of Lemma~\ref{lem:hyp} for $C$ and for $Y$ put
\[
  v_1=\eps_{O_0\cup O_1},\quad v_2=\eps_{O_0\cup O_2}\ \in H_1(C),\qquad
  y_1=\eps_{\{Q_0,Q_2\}},\quad y_2=\eps_{\{R_+,R_-\}}\ \in H_1(Y).
\]

\begin{lemma}\label{lem:B}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(1+b_*)\gamma=\pair{\gamma}{v_2}\,v_1+\pair{\gamma}{v_1}\,v_2$ for all $\gamma\in H_1(C)$.
\item $q_*v_1=y_1$ and $q_*v_2=y_2$.
\item $\pair{v_1}{v_2}=0$, $\pair{y_1}{y_2}=0$, $v_1\neq0$ and $y_1\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) It suffices to take $\gamma=\eps_{\{p,p'\}}$ with $p\in O_j$, $p'\in O_k$. By
Lemma~\ref{lem:hyp}(ii), $(1+b_*)\gamma$ is the class of $\{p,p'\}\triangle\{\ol b p,\ol bp'\}$, which is
$O_j\cup O_k$ if $j\ne k$ and empty if $j=k$. Since a set and its complement define the same class,
$\eps_{O_j\cup O_k}$ equals $v_1$ for $\{j,k\}=\{0,1\}$ or $\{2,3\}$, equals $v_2$ for $\{0,2\}$ or
$\{1,3\}$, and equals $v_1+v_2$ for $\{0,3\}$ or $\{1,2\}$. On the other hand, by Lemma~\ref{lem:hyp}(i),
$\pair{\gamma}{v_1}=1$ exactly if one of $j,k$ lies in $\{0,1\}$ and the other does not, and
$\pair{\gamma}{v_2}=1$ exactly if one of $j,k$ lies in $\{0,2\}$ and the other does not. Comparing the
four cases gives the formula.

(ii) By Lemma~\ref{lem:hyp}(iii), $q_*v_1$ is the class of $\{Q_0,Q_1\}\triangle\{Q_1,Q_2\}=\{Q_0,Q_2\}$, and
$q_*v_2$ is the class of $\{Q_0,Q_1\}\triangle\{Q_2,Q_3\}$, whose complement is $\{R_+,R_-\}$.

(iii) $(O_0\cup O_1)\cap(O_0\cup O_2)=O_0$ has two elements, $\{Q_0,Q_2\}\cap\{R_+,R_-\}=\emptyset$, and
neither $O_0\cup O_1$ nor $\{Q_0,Q_2\}$ is empty or the whole branch set.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(B)}]
Since $k_C$ and $k_Y$ are even, $[D]_2=\tau_D$, and by Lemma~\ref{lem:class}(iii) and Lemma~\ref{lem:B}
\[
  \tau_D(\gamma,\delta)=\pair{q_*(1+b_*)\gamma}{\delta}
  =\pair{\gamma}{v_2}\pair{y_1}{\delta}+\pair{\gamma}{v_1}\pair{y_2}{\delta},
  \qquad\text{i.e.}\quad \tau_D=v_2\fl\times y_1\fl+v_1\fl\times y_2\fl .
\]
Put $w=v_1\fl\times1+1\times y_1\fl$ and $z=v_2\fl\times1+1\times y_2\fl$. By \eqref{eq:cup},
\eqref{eq:cupX} and Lemma~\ref{lem:B}(iii),
\[
  w\cup z=\pair{v_1}{v_2}P_C\times1+v_1\fl\times y_2\fl+v_2\fl\times y_1\fl+\pair{y_1}{y_2}\,1\times P_Y
  =[D]_2 .
\]
So \eqref{eq:crit} holds for $L=\langle w\rangle$, with $r=\rho_C=\rho_Y=1$. Let $S_B$ be a double cover of
$Z=(C\times Y)_L$ as in Proposition~\ref{prop:crit}. Proposition~\ref{prop:inv}, with $(g_X,g_Y)=(3,2)$,
$k_X=2$ and $k_Y=4$, gives: $S_B\to C\times Y$ has degree $4$; $\sigma(S_B)=8$, $e(S_B)=48$, $K^2=120$;
$S_B\to C$ is a Kodaira fibration with fibre genus $1+4+2=7$; and $S_B\to Y$ is a Kodaira fibration with
fibre genus $1+8+4=13$.
\end{proof}

\begin{remark}[Relation to \cite{LLR}]\label{rem:B}
(a) By symmetry, \eqref{eq:crit} also holds for $\langle z\rangle$ and for $\langle w+z\rangle$.

(b) The preimage of $D$ under $1\times q\colon C\times C\to C\times Y$ is
$\Gamma_{\id}\sqcup\Gamma_a\sqcup\Gamma_b\sqcup\Gamma_{ab}$, the configuration of four graphs of
\cite[Example~6.9]{LLR}. The class $y_2\fl$ is the class of the double cover $q$ (it vanishes on
$\im q_*$), so $z$ pulls back to $v_2\fl\times1$ on $C\times C$. Hence, for $L=\langle z\rangle$, the
pull-back of $S_B$ to $C\times C$ is a double cover of $C'\times C$, where $C'\to C$ is the \'etale double
cover defined by $v_2\fl$, branched over the preimage of the four graphs. By Proposition~\ref{prop:inv}
this is a surface with $\sigma=16$ and fibrations of type $(7,5)$ and $(13,3)$, the invariants of
\cite[Table~3, Example~6.9]{LLR}, and $S_B$ is its quotient by a fixed-point-free involution. Passing to
the quotient halves the signature and replaces the bases of genus $5$ and $3$ by bases of genus $3$
and $2$. In the terminology of \cite{LLR}, the configuration of four graphs has virtual signature $8$
\cite[Example~5.10]{LLR}, which is realised there after a base change of degree $2$ with signature
$16$; the surface $S_B$ has signature $8$, and for $L=\langle z\rangle$ its fibres over $C$ are double covers
of $C$ branched in the four points $p$, $a(p)$, $b(p)$, $ab(p)$, but $Z\to C$ is a non-trivial bundle with
fibre $C$.

(c) The image of $D$ in $(C/\langle b\rangle)\times Y$ is the image of $C$, a curve of bidegree $(2,2)$
on a product of two curves of genus $2$; this is the configuration of \cite[Example~6.6]{LLR}.
\end{remark}

\section{Proof of Theorem \texorpdfstring{\ref{thm:main}\textup{(C)}}{1.1(C)}}\label{sec:C}

\subsection{The curve and three automorphisms}
Let $X\subset\PP(1,1,3)$ be the curve
\[
  y^2=f(x_1,x_2):=x_1x_2(x_1^4-x_2^4),
\]
of genus $2$; in the coordinate $x=x_1/x_2$ its branch set is $B=\{0,\infty,1,-1,i,-i\}$, the set of
vertices of a regular octahedron on the Riemann sphere. A matrix $M\in\mathrm{SL}_2(\C)$ with
$f\circ M=f$ defines an automorphism $(x_1:x_2:y)\mapsto(M(x_1,x_2):y)$ of $X$, and $-1$ acts as the
hyperelliptic involution. Let
\[
  M_s=\frac12\begin{pmatrix}1+i&1+i\\-1+i&1-i\end{pmatrix},\qquad
  M_{s'}=\frac12\begin{pmatrix}1+i&1-i\\-1-i&1-i\end{pmatrix},\qquad
  M_s^{-1}M_{s'}=\frac12\begin{pmatrix}1+i&-1-i\\1-i&1-i\end{pmatrix}.
\]

\begin{lemma}\label{lem:C1}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $f\circ M_s=f\circ M_{s'}=f$; let $s,s'\in\Aut(X)$ be the corresponding automorphisms.
\item The M\"obius transformations induced by $s$, $s'$ and $s^{-1}s'$ are
\[
  \ol s(x)=\frac{i(1+x)}{1-x},\qquad \ol s'(x)=\frac{1+ix}{1-ix},\qquad
  \ol{s^{-1}s'}(x)=\frac{i(x-1)}{x+1},
\]
and they permute $B$ as follows:
\[
  \ol s:\ 0\to i\to-1\to0,\ \ \infty\to-i\to1\to\infty;\qquad
  \ol s':\ 0\to1\to i\to0,\ \ \infty\to-1\to-i\to\infty;
\]
\[
  \ol{s^{-1}s'}:\ 0\to-i\to1\to0,\ \ \infty\to i\to-1\to\infty .
\]
\item $s$, $s'$ and $s^{-1}s'$ have no fixed points on $X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have $M_s(x_1,x_2)=\frac{1+i}2\,(x_1+x_2,\ i(x_1-x_2))=:(x_1',x_2')$. Hence
$x_1'x_2'=\frac{(1+i)^2}{4}\,i\,(x_1^2-x_2^2)=-\frac12(x_1^2-x_2^2)$ and
$x_1'^4-x_2'^4=\frac{(1+i)^4}{16}\bigl((x_1+x_2)^4-(x_1-x_2)^4\bigr)=-2x_1x_2(x_1^2+x_2^2)$, and the product
of these two expressions is $f(x_1,x_2)$. Similarly
$M_{s'}(x_1,x_2)=\frac{1-i}2\,(x_2+ix_1,\ x_2-ix_1)=:(x_1',x_2')$, so
$x_1'x_2'=\frac{(1-i)^2}4(x_1^2+x_2^2)=-\frac i2(x_1^2+x_2^2)$ and
$x_1'^4-x_2'^4=\frac{(1-i)^4}{16}\bigl((x_2+ix_1)^4-(x_2-ix_1)^4\bigr)=2i\,x_1x_2(x_1^2-x_2^2)$, whose
product is again $f(x_1,x_2)$.

(ii) is a direct computation.

(iii) Each of the three matrices $M$ has determinant $1$ and trace $1$, so its eigenvalues $\mu$ satisfy
$\mu^2-\mu+1=0$, hence $\mu^3=-1$. A fixed point $(x_1:x_2:y)$ of the corresponding automorphism
satisfies $M(x_1,x_2)=\mu(x_1,x_2)$ and $y=\mu^3y$ for some $\mu$; then $\mu$ is an eigenvalue, so
$y=0$, and $(x_1:x_2)$ is a point of $B$ fixed by the M\"obius transformation, which contradicts (ii).
\end{proof}

By Lemma~\ref{lem:C1}(iii) the graphs of $\id$, $s$ and $s'$ are pairwise disjoint, so
\[
  D=\Delta\sqcup\Gamma_s\sqcup\Gamma_{s'}\subset X\times X
\]
is a double \'etale curve with $k_X=k_Y=3$. The automorphisms $s$, $s'$ lie in a subgroup of $\Aut(X)$
isomorphic to $\mathrm{SL}(2,3)$ (the binary tetrahedral group), and $D$ is a configuration of the type
considered in \cite[Example~5.8]{CR} and \cite[Example~6.5]{LLR}, where it is used for triple covers.

\subsection{The class of \texorpdfstring{$D$}{D}}
The three pairs of opposite vertices of the octahedron give the classes
\[
  \alpha_I=\eps_{\{0,\infty\}},\qquad \alpha_J=\eps_{\{i,-i\}},\qquad \alpha_K=\eps_{\{1,-1\}}
  \qquad\text{in }H_1(X),
\]
with $\alpha_I+\alpha_J+\alpha_K=\eps_B=0$ and $\pair{\alpha_I}{\alpha_K}=0$.

\begin{lemma}\label{lem:C2}
$(1+s_*+s'_*)\gamma=\pair{\gamma}{\alpha_I}\,\alpha_K+\pair{\gamma}{\alpha_K}\,\alpha_J$ for all
$\gamma\in H_1(X)$.
\end{lemma}

\begin{proof}
The classes $\alpha_I$, $\alpha_K$, $\eps_{\{0,1\}}$, $\eps_{\{0,i\}}$ form a basis of $H_1(X)$, because
their matrix of intersection numbers, computed with Lemma~\ref{lem:hyp}(i), is invertible. By
Lemma~\ref{lem:hyp}(ii) and Lemma~\ref{lem:C1}(ii), the left-hand side is:
\[
\begin{aligned}
\alpha_I&:\ \{0,\infty\}\triangle\{i,-i\}\triangle\{1,-1\}=B, &&\text{class }0;\\
\alpha_K&:\ \{1,-1\}\triangle\{\infty,0\}\triangle\{i,-i\}=B, &&\text{class }0;\\
\eps_{\{0,1\}}&:\ \{0,1\}\triangle\{i,\infty\}\triangle\{1,i\}=\{0,\infty\}, &&\text{class }\alpha_I;\\
\eps_{\{0,i\}}&:\ \{0,i\}\triangle\{i,-1\}\triangle\{1,0\}=\{1,-1\}, &&\text{class }\alpha_K .
\end{aligned}
\]
The right-hand side is $0$, $0$, $\alpha_K+\alpha_J=\alpha_I$ and $\alpha_K$, respectively, since
$(\pair{\gamma}{\alpha_I},\pair{\gamma}{\alpha_K})$ is $(0,0)$, $(0,0)$, $(1,1)$ and $(1,0)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(C)}]
By Lemma~\ref{lem:class} and Lemma~\ref{lem:C2}, since $k_X=k_Y=3$,
\[
  [D]_2=P_X\times1+1\times P_X+\tau_D,\qquad \tau_D=\alpha_I\fl\times\alpha_K\fl+\alpha_K\fl\times\alpha_J\fl .
\]
Let $\beta=\eps_{\{0,1\}}\fl$, so that $\alpha_K\fl\cup\beta=P_X$ by \eqref{eq:cupX}. By \eqref{eq:cup},
\[
  (\alpha_K\fl\times1)\cup(\beta\times1+1\times\alpha_J\fl)=P_X\times1+\alpha_K\fl\times\alpha_J\fl,\qquad
  (1\times\alpha_K\fl)\cup(\alpha_I\fl\times1+1\times\beta)=\alpha_I\fl\times\alpha_K\fl+1\times P_X ,
\]
and the sum is $[D]_2$. So \eqref{eq:crit} holds for
\[
  L=\langle\alpha_K\fl\times1,\ 1\times\alpha_K\fl\rangle ,\qquad r=2,\quad\rho_X=\rho_Y=1 .
\]
Here $Z=(X\times X)_L=H\times H$, where $H\to X$ is the \'etale double cover defined by $\alpha_K\fl$, a
curve of genus $3$. Let $S_C\to H\times H$ be a double cover as in Proposition~\ref{prop:crit}.
Proposition~\ref{prop:inv}, with $g_X=g_Y=2$ and $k_X=3$, gives $\sigma(S_C)=12$, $e(S_C)=56$, $K^2=148$,
and both projections $S_C\to H$ are Kodaira fibrations with base genus $1+2=3$ and fibre genus
$1+4+3=8$.
\end{proof}

\begin{remark}\label{rem:H}
The curve $H$ is isomorphic to $v^2=t^8-1$; this is not used elsewhere. Indeed, adjoining
$z=\sqrt{x^2-1}$ to the function field of $X$ gives an \'etale double cover, since the divisor of
$(x-1)/(x+1)$ is $2w_1-2w_{-1}$. Its class in $H^1(X)$ is non-zero and invariant under the automorphisms
of $X$ lying over the rotations which fix $1$ and $-1$, and $\alpha_K\fl$ is the only such class by
Lemma~\ref{lem:hyp}(ii); so this cover is $H$. Substituting $x=(t^2+1)/2t$, $z=(t^2-1)/2t$ gives
$(4t^2y/z)^2=2t(t^2+1)(t^4+6t^2+1)$, a hyperelliptic curve of genus $3$ whose branch points are $it'$
with $t'\in\{0,\infty,\pm1,\pm\tan\frac\pi8,\pm\tan\frac{3\pi}8\}$. The M\"obius transformation
$t'\mapsto(1+it')/(1-it')$ maps these eight points to the eighth roots of unity.
\end{remark}

\begin{remark}
In \cite[Example~6.5]{LLR} the triple cover branched over the same kind of configuration, after a base
change of degree $9$, has $\sigma=48$ and fibrations of type $(7,10)$ and $(55,2)$. The other subspaces
$L$ of dimension $2$ for the curve $D$ above (Table~\ref{tab:machine}) also give $\sigma=12$. By
Proposition~\ref{prop:inv}, those of type $(\rho_X,\rho_Y)=(2,2)$ give two fibrations of type $(15,2)$,
and those of type $(1,2)$ or $(2,1)$ give one fibration of type $(15,2)$ and one of type $(8,3)$. The
pair $(15,2)$ is covered by \eqref{eq:BK}.
\end{remark}

\section{Proof of Theorem \texorpdfstring{\ref{thm:main}\textup{(D)}}{1.1(D)}}\label{sec:D}

\subsection{Ordered roots of a quartic polynomial}
Let $c_2,c_3\in\C$ and $f(t)=t^4+c_2t^2-c_3t$. Throughout this section we assume:
\begin{itemize}
\item[$(\ast)$] the derivative $f'(t)=4t^3+2c_2t-c_3$ has three distinct roots $t_1,t_2,t_3$, and the
critical values $f(t_1)$, $f(t_2)$, $f(t_3)$ are pairwise distinct.
\end{itemize}
For example, $(c_2,c_3)=(0,1)$ satisfies $(\ast)$: then $t_i^3=\frac14$ and $f(t_i)=-\frac34t_i$. Note that
$t_1+t_2+t_3=0$. Using $f'(t_i)=0$ one checks that
\begin{equation}\label{eq:cocrit}
  f(t)-f(t_i)=(t-t_i)^2\,\bigl(t^2+2t_it+3t_i^2+c_2\bigr).
\end{equation}
We denote the roots of the quadratic factor by $P_i^+$, $P_i^-$ and call them the \emph{co-critical
points} of $t_i$.

\begin{lemma}\label{lem:quartic}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $z\in\C$ the polynomial $f(t)-z$ has four simple roots, unless $z=f(t_i)$ for some $i$; in
that case its roots are $t_i$, which is a double root, and the simple roots $P_i^+\ne P_i^-$. The nine
numbers $t_i$, $P_i^\pm$ are pairwise distinct.
\item The six numbers $\pm2t_i$ are pairwise distinct.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A multiple root of $f(t)-z$ is a root of $f'$, so it is one of the $t_i$, and then $z=f(t_i)$. By
$(\ast)$ the index $i$ is determined by $z$, and $t_i$ is not a triple root because it is a simple root
of $f'$. Hence $f(t)-f(t_i)$ has the double root $t_i$ and two simple roots, which are $P_i^\pm$ by
\eqref{eq:cocrit}. Since $f$ takes the value $f(t_i)$ at $t_i$ and at $P_i^\pm$, and these values are
distinct for different $i$, the nine numbers are pairwise distinct.

(ii) If some $t_i$ were $0$, or if $t_i+t_k=0$ for some $i\ne k$, then $0$ would be a root of $f'$,
because $t_1+t_2+t_3=0$. Then $c_3=0$, the polynomial $f$ is even, and the other two roots $\pm t$ of
$f'$ have the same critical value, contradicting $(\ast)$.
\end{proof}

Let $e_1,\dots,e_4$ be the elementary symmetric polynomials in $u_1,\dots,u_4$, and let
\[
  W=\bigl\{(u_0:u_1:\dots:u_4)\in\PP^4 \ :\ e_1=0,\ \ e_2=c_2u_0^2,\ \ e_3=c_3u_0^3\bigr\},\qquad
  W^\circ=W\cap\{u_0=1\}.
\]
A point $(u_1,\dots,u_4)\in\C^4$ lies in $W^\circ$ if and only if $\prod_m(t-u_m)=f(t)-z$ with
$z=-e_4(u)$. Thus the points of $W^\circ$ are the ordered quadruples of roots of the polynomials
$f(t)-z$, $z\in\C$. The symmetric group $\mathfrak S_4$ acts on $W$ by permuting $u_1,\dots,u_4$; we
write $(a\,b)$ for the transposition which exchanges $u_a$ and $u_b$, and similarly for other
permutations.

\begin{lemma}\label{lem:W}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $W$ is a smooth connected curve of genus $4$, and $W\setminus W^\circ$ consists of six points.
\item The fixed points of a transposition $(a\,b)$ on $W$ are the six points of $W^\circ$ with
$u_a=u_b$; at such a point $u_a=u_b=t_i$ for some $i$, and the other two coordinates are $P_i^+$ and
$P_i^-$.
\item A product of two disjoint transpositions has exactly two fixed points on $W$, and an element of
order $3$ has none.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The partial derivative of $e_k$ with respect to $u_m$ is the elementary symmetric polynomial of
degree $k-1$ in the other three variables. At a point with $e_1=0$ these are $1$, $-u_m$ and $e_2+u_m^2$
for $k=1,2,3$. So at such a point the Jacobian matrix of $(e_1,e_2,e_3)$ with respect to $u_1,\dots,u_4$
has the columns $(1,-u_m,e_2+u_m^2)$, and it has rank $3$ as soon as three of the $u_m$ are distinct. By
Lemma~\ref{lem:quartic}(i) this is the case at every point of $W^\circ$. The points of $W$ with $u_0=0$
satisfy $e_1=e_2=e_3=0$, that is, $\prod_m(t-u_m)=t^4+e_4$; these are the six points obtained from
$(0:1:\mathrm i:-1:-\mathrm i)$ by permuting the last four coordinates, and the same computation shows
that $W$ is smooth there. Hence $W$ is a smooth complete intersection of a quadric and a cubic in the
hyperplane $\{e_1=0\}\cong\PP^3$; such a curve is connected and has genus $4$.

(ii), (iii) A point of $W^\circ$ which is fixed by a permutation $\ne1$ has two equal coordinates. By
Lemma~\ref{lem:quartic}(i) it then has exactly two equal coordinates $u_a=u_b=t_i$, the other two are
$P_i^\pm$, and its stabiliser is generated by $(a\,b)$; there are $3\cdot2$ such points for given
$a,b$. A permutation fixes the point $(0:1:\mathrm i:-1:-\mathrm i)$ if and only if it multiplies the
vector $(1,\mathrm i,-1,-\mathrm i)$ by a scalar, so the stabiliser of this point is cyclic of order
$4$, and the same holds for the other five points with $u_0=0$. The group $\mathfrak S_4$ has three
cyclic subgroups of order $4$; they are conjugate, so each of them is the stabiliser of two of the six
points. A product of two disjoint transpositions lies in exactly one of these subgroups, and it fixes no
point of $W^\circ$; elements of order $3$ lie in none of the stabilisers.
\end{proof}

\subsection{The curves \texorpdfstring{$X$}{X} and \texorpdfstring{$Y$}{Y}}
Let $\rho=(1\,2\,3)$ and $j=(1\,2)(3\,4)$, and let
\[
  p\colon W\to X=W/\langle\rho\rangle,\qquad q\colon W\to Y=W/\langle j\rangle
\]
be the quotient maps. By Lemma~\ref{lem:W}, $p$ is \'etale of degree $3$ and $q$ is a double cover
branched in two points, so $X$ and $Y$ have genus $2$ by the Riemann--Hurwitz formula. The transposition
$(1\,2)$ normalises $\langle\rho\rangle$ and commutes with $j$, so it induces involutions $\iota_X$ of
$X$ and $\iota_Y$ of $Y$.

\begin{lemma}\label{lem:XY}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The function $u_4/u_0$ on $W$ induces an isomorphism $X/\iota_X\cong\PP^1$. Hence $\iota_X$ is the
hyperelliptic involution of $X$, and the branch set of $X\to\PP^1$ is $B_X=\{P_i^\pm : i=1,2,3\}$. If
$P\in\{P_i^+,P_i^-\}$ and $\bar P$ denotes the other co-critical point of $t_i$, then the points of $W$
above the Weierstrass point $w_P\in X$ are
\[
  x_1=(\bar P,t_i,t_i,P),\qquad x_2=(t_i,\bar P,t_i,P),\qquad x_3=(t_i,t_i,\bar P,P).
\]
\item The function $s=(u_1+u_2)/u_0$ on $W$ induces an isomorphism $Y/\iota_Y\cong\PP^1$. Hence
$\iota_Y$ is the hyperelliptic involution of $Y$, and the branch set of $Y\to\PP^1$ is
$B_Y=\{\pm2t_i : i=1,2,3\}$. The point $q(x_3)$ is the Weierstrass point $w'_{2t_i}$ of $Y$ above $2t_i$.
\item $X$ and $Y$ are isomorphic to the curves of Theorem~\ref{thm:main}\textup{(D)}.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For a general $u\in\C$ the points of $W$ with $u_4=u$ are the six orderings $(u_1,u_2,u_3)$ of the
other three roots of $f(t)=f(u)$. So $u_4\colon W\to\PP^1$ has degree $6$. It is invariant under the group
$\mathfrak S_3$ of permutations of $u_1,u_2,u_3$, which has order $6$ and is generated by $\rho$ and
$(1\,2)$; hence it induces an isomorphism $W/\mathfrak S_3=X/\iota_X\to\PP^1$. A point of $X$ is fixed
by $\iota_X$ if and only if the points of $W$ above it are fixed by one of the three transpositions in
$\mathfrak S_3$. By Lemma~\ref{lem:W}(ii) these are the points with $u_a=u_b=t_i$ for some
$a,b\le3$, and $u_4$ takes the values $P_i^\pm$ on them. The points of $W$ with $u_4=P$ are those for
which $(u_1,u_2,u_3)$ is an ordering of the other roots $t_i,t_i,\bar P$ of $f(t)=f(P)$.

(ii) Put $\pi_1=u_1u_2$ and $\pi_2=u_3u_4$. On $W^\circ$ we have $u_3+u_4=-s$, hence
$c_2=e_2=\pi_1+\pi_2-s^2$ and $c_3=e_3=s(\pi_2-\pi_1)$. So for $s\ne0$ the numbers $\pi_1$ and $\pi_2$
are determined by $s$, and then so are the sets $\{u_1,u_2\}$ and $\{u_3,u_4\}$: the function $s$ takes
a general value in at most four points of $W$. Since $s$ is not constant and is invariant under the
group generated by $(1\,2)$ and $(3\,4)$, which has order $4$ and is generated by $j$ and $(1\,2)$, it
induces an isomorphism $Y/\iota_Y\to\PP^1$. The fixed points of $\iota_Y$ are the images of the fixed
points of $(1\,2)$ and of $(3\,4)=(1\,2)j$ on $W$. On these $u_1=u_2=t_i$ and $s=2t_i$, respectively
$u_3=u_4=t_i$ and $s=-(u_3+u_4)=-2t_i$; the six values are distinct by Lemma~\ref{lem:quartic}(ii). The
point $x_3$ is fixed by $(1\,2)$, and $s(x_3)=2t_i$.

(iii) A curve of genus $2$ is determined by the branch set of its hyperelliptic map. For $u\in\C$ let
$g_u(t)=(f(t)-f(u))/(t-u)=t^3+ut^2+(u^2+c_2)t+(u^3+c_2u-c_3)$. By Lemma~\ref{lem:quartic}(i), $g_u$ has
a multiple root if and only if $u\in B_X$. The discriminant of $g_u$ is the polynomial
$-4(u^2+c_2)(2u^2+c_2)^2+4c_3u(10u^2+9c_2)-27c_3^2$ of degree $6$ in $u$, so its roots are simple and
form the set $B_X$; this gives the equation of $X$. For $Y$, the equation $f'(t_i)=0$ gives
$2t_i(4t_i^2+2c_2)=2c_3$, so $\pm2t_i$ are roots of the monic polynomial $s^2(s^2+2c_2)^2-4c_3^2$ of
degree $6$, which is therefore equal to $\prod_i(s^2-4t_i^2)$.
\end{proof}

\subsection{The branch curve}

\begin{lemma}\label{lem:DW}
The map $(p,q)\colon W\to X\times Y$ is an embedding. Its image $D$ is a smooth curve; the projection
$D\to X$ is \'etale of degree $k_X=3$, and $D\to Y$ has degree $k_Y=2$ and two branch points. Moreover
$D^2=-4$.
\end{lemma}

\begin{proof}
The map is an immersion because $p$ is \'etale. Suppose that two points $x\ne x'$ of $W$ have the same
image. Then $x'=jx$, and $x'=\rho^ax$ with $a\in\{1,2\}$, so $\rho^{-a}j$ fixes $x$. But $j$ lies in the
normal subgroup of order $4$ of the alternating group $\mathfrak A_4$, and $\rho^{-a}$ does not; hence
$\rho^{-a}j$ has order $3$, which contradicts Lemma~\ref{lem:W}(iii). The degrees are those of $p$ and
$q$, and $D^2=-2k_Y(g_Y-1)$ by Proposition~\ref{prop:invX}(i).
\end{proof}

The next lemma computes the correspondence defined by $D$ on the homology with coefficients in $\F$. We
use the notation of Lemma~\ref{lem:hyp} for $X$ and for $Y$, with $\eps_S\in H_1(X)$ for
$S\in\EE(B_X)$ and $\eps'_T\in H_1(Y)$ for $T\in\EE(B_Y)$.

\begin{lemma}\label{lem:TD}
Let $\varpi\colon B_X\to B_Y$ be the map $P_i^\pm\mapsto 2t_i$. Then for every $S\in\EE(B_X)$
\[
  q_*p^!\,\eps_S=\eps'_{\varpi_*S},
\]
where $\varpi_*S\subset B_Y$ is the set of points with an odd number of preimages in $S$.
\end{lemma}

\begin{proof}
Let $\kappa$ be the isomorphism between the first homology group and the $2$-torsion of the Jacobian from
the proof of Lemma~\ref{lem:hyp}. As noted there, for a finite map $h$ of curves $\kappa$ is compatible
with $h_*$ and the push-forward of divisor classes. It is also compatible with the transfer $h^!$ and
the pull-back of divisor classes: if $c$ is a $1$-chain with boundary $\mathfrak d$, then the preimage
$h^!c$ has boundary $h^*\mathfrak d$, and the integral of a holomorphic $1$-form $\omega$ over $h^!c$ is
the integral of its trace over $c$. Hence $q_*p^!$ corresponds to the homomorphism
$[\mathfrak d]\mapsto[q_*p^*\mathfrak d]$ from the $2$-torsion of the Jacobian of $X$ to that of $Y$.

Let $P\in\{P_i^+,P_i^-\}$. Since $p$ is \'etale, $p^*(w_P)=x_1+x_2+x_3$ with the points of
Lemma~\ref{lem:XY}(i), and $q(x_3)=w'_{2t_i}$ by Lemma~\ref{lem:XY}(ii). Moreover $x_2=(1\,2)\,x_1$, so
$q(x_2)=\iota_Y(q(x_1))$, and $q(x_1)+q(x_2)$ is the pull-back of a point of $\PP^1$; its class
$\mathfrak h_Y$ does not depend on $P$. Therefore
\[
  q_*p^*[w_P]=[w'_{2t_i}]+\mathfrak h_Y\qquad\text{for both points }P\in\{P_i^+,P_i^-\}.
\]
For $P,P'\in B_X$ we obtain $q_*p^*[w_P-w_{P'}]=[w'_{\varpi(P)}-w'_{\varpi(P')}]$, that is,
$q_*p^!\,\eps_{\{P,P'\}}=\eps'_{\{\varpi(P),\varpi(P')\}}$ if $\varpi(P)\ne\varpi(P')$, and
$q_*p^!\,\eps_{\{P,P'\}}=0$ otherwise. The pairs generate $\EE(B_X)$, and both sides of the assertion are
additive in $S$.
\end{proof}

\begin{proposition}\label{prop:D}
For $\{i,k,l\}=\{1,2,3\}$ let
\[
  \mu_i=\eps_{\{P_i^+,P_i^-\}}\in H_1(X),\qquad \nu_i=\eps'_{\{2t_k,\,2t_l\}}\in H_1(Y).
\]
Then
\[
  [D]_2=(\mu_3\fl\times1+1\times\nu_3\fl)\cup(\mu_2\fl\times1+1\times\nu_2\fl).
\]
Consequently each of the three lines $L_i=\langle\mu_i\fl\times1+1\times\nu_i\fl\rangle$, $i=1,2,3$,
satisfies \eqref{eq:crit}, with $r=\rho_X=\rho_Y=1$.
\end{proposition}

\begin{proof}
For cycles $\gamma\subset X$ and $\delta\subset Y$ in general position, the points of
$D\cap(\gamma\times\delta)$ correspond to the points of $p^{-1}(\gamma)\cap q^{-1}(\delta)$ in $W$. Hence
$\tau_D(\gamma,\delta)=\pair{p^!\gamma}{q^!\delta}=\pair{q_*p^!\gamma}{\delta}$.

Let $S\in\EE(B_X)$ and $n_i=|S\cap\{P_i^+,P_i^-\}|\bmod2$, so that $n_i=\pair{\mu_i}{\eps_S}$ by
Lemma~\ref{lem:hyp}(i), and $n_1+n_2+n_3=0$. Then $\varpi_*S=\{2t_i : n_i=1\}$, and Lemma~\ref{lem:TD}
gives $q_*p^!\,\eps_S=n_2\nu_3+n_3\nu_2$ in each of the four cases. Therefore
$\tau_D(\gamma,\delta)=\pair{\mu_2}{\gamma}\pair{\nu_3}{\delta}+\pair{\mu_3}{\gamma}\pair{\nu_2}{\delta}$,
that is, $\tau_D=\mu_2\fl\times\nu_3\fl+\mu_3\fl\times\nu_2\fl$. Since $k_X=3$ and $k_Y=2$,
Proposition~\ref{prop:invX}(i) gives
\[
  [D]_2=1\times P_Y+\mu_2\fl\times\nu_3\fl+\mu_3\fl\times\nu_2\fl .
\]
On the other hand $\pair{\mu_3}{\mu_2}=0$ and $\pair{\nu_3}{\nu_2}=|\{2t_1,2t_2\}\cap\{2t_1,2t_3\}|=1$
by Lemma~\ref{lem:hyp}(i), so \eqref{eq:cupX} and \eqref{eq:cup} give the same value for the cup
product in the statement. Finally $\mu_1=\mu_2+\mu_3$ and $\nu_1=\nu_2+\nu_3$, and the cup square of a
class in $H^1(X\times Y)$ vanishes by \eqref{eq:cup}; so if $w_i$ denotes the generator of $L_i$, then
$w_1=w_2+w_3$ and $[D]_2=w_3\cup w_2=w_3\cup w_1=w_1\cup w_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(D)}]
Let $L=L_3$, let $Z=(X\times Y)_L$, and let $S_D\to Z$ be a double cover branched over the preimage of
$D$; it exists by Propositions~\ref{prop:D} and~\ref{prop:invX}(ii). The map $S_D\to X\times Y$ has degree
$4$. By Proposition~\ref{prop:invX}(iii) with $r=\rho_Y=1$, $k_X=3$, $k_Y=2$ and $g_X=g_Y=2$ we get
$\sigma(S_D)=4$ and $e(S_D)=28$, hence $K^2=68$ and $\chi(\mathcal O)=8$, and $S_D\to X$ is a Kodaira
fibration with base genus $2$ and fibre genus $1+4+3=8$. The curves $X$ and $Y$ are those of the theorem
by Lemma~\ref{lem:XY}(iii).
\end{proof}

\begin{remark}\label{rem:D}
(1) Each fibre of $S_D\to X$ is a double cover, branched in six points, of an \'etale double cover of
$Y$. The map $S_D\to Y$ is not a submersion by Proposition~\ref{prop:invX}(iv), because $D\to Y$ has two
branch points.

(2) The curve $D$ can be described without $W$. On $W$ the functions $u=u_4$ and $s=u_1+u_2$ satisfy
$g_u(-u-s)=0$, since $-u-s=u_3$ is a root of $g_u$, and $g_u(-u-s)=-(2su^2+2s^2u+s^3+c_2s+c_3)$. So
$D$ lies above the curve $2su^2+2s^2u+s^3+c_2s+c_3=0$ in $\PP^1\times\PP^1$.

(3) According to the ancillary script, $L_1$, $L_2$, $L_3$ are the only subspaces of dimension $1$ which
satisfy \eqref{eq:crit} for $D$ (Table~\ref{tab:machine}).
\end{remark}

\section{Geography and questions}\label{sec:geo}

Table~\ref{tab:geo} shows the pairs $(g,h)$ not covered by \eqref{eq:BK}. Besides \cite{BK}, we compared
with the tables of \cite{LLR}, whose examples with base genus at most $4$ have (fibre genus, base genus)
$(49,2)$, $(55,2)$, $(25,2)$, $(21,3)$, $(41,3)$, $(81,3)$, $(161,3)$ and $(13,3)$, and with the examples
of \cite{PS}, which have fibre genus $41$ over a base of genus $2$. The statement that the pairs of
Corollary~\ref{cor:geo} are new rests on these sources and on web searches made on 30 and 31 December 2026; we
may have missed relevant work.

\begin{table}[ht]
\centering
\begin{tabular}{@{}ll@{}}
\toprule
$h=2$ & $g=3$ (excluded by \cite{Ham}), $4$, $5$, $6$, $7$, $\mathbf8$, $9$, $10$, $\mathbf{11}$ \cite{Pir}, $12$,
$\mathbf{13}$, $14$\\
$h=3$ & $g=3$, $4$, $5$, $6$, $\mathbf7$, $\mathbf8$\\
$h=4$ & $g=3$\\
\bottomrule
\end{tabular}
\medskip
\caption{The $19$ pairs $(g,h)$ left open by \cite[Theorem~1]{BK}. Bold: a Kodaira fibration with fibre
genus $g$ and base genus $h$ exists, by \cite{Pir} (see Proposition~\ref{prop:diag}) for $(11,2)$ and by
Theorem~\ref{thm:main} for the others. The remaining $13$ pairs other than $(3,2)$ are
open.}\label{tab:geo}
\end{table}

\begin{remark}\label{rem:42}
For Kodaira fibrations, as opposed to arbitrary surface bundles, two simple observations restrict the
list further. First, the pair $(4,2)$ does not occur: a Kodaira fibration with $g=4$ and $h=2$ would have
$e=12$ and $\sigma\ge4$, hence $K^2=3\sigma+2e\ge3e$, contradicting the inequality $K^2<3e$ of Liu
\cite{Liu}; an improvement to $K^2\le(3-\epsilon)e$ with an absolute constant $\epsilon>0$ is the main
result of the preprint \cite{Lin}. Second, fibre genus $3$ cannot be reached by branched covers of products. Let
$f\colon S\to B$ be a Kodaira fibration and $\varphi\colon S\to B\times C$ a finite map over $B$, where
$C$ is a curve of genus at least $2$. Then $\varphi$ is not an isomorphism, so it restricts to maps of
some degree $d\ge2$ from the fibres $F$ of $f$ to $C$. If $F$ had genus $3$, the Riemann--Hurwitz formula
would force $d=2$, $C$ of genus $2$ and all these maps to be \'etale; then $\varphi$ would be \'etale,
because its Jacobian determinant at a point is the derivative of its restriction to the fibre, and
$\sigma(S)$ would vanish.
\end{remark}

\begin{question}
Is there a surface bundle with non-zero signature, or even a Kodaira fibration, for the remaining pairs
of Table~\ref{tab:geo}, for instance for $(g,3)$ with $g\le 6$ or for $(12,2)$ and $(14,2)$?
\end{question}

\begin{question}
Polizzi and Sabatino asked for the minimal signature and the minimal fibre genus of a double Kodaira
fibration over $\Sigma_2\times\Sigma_2$ \cite[after Corollary~4.8]{PS}. By \cite{Pir} the minimal signature
is $4$, and the fibre genus $11$ of his surface is minimal among covers branched over the diagonal
\cite[Proposition~3]{Pir}. Is there a double Kodaira fibration over $\Sigma_2\times\Sigma_2$ with a fibre
genus smaller than $11$? The surface $S_A$ is a second example, not branched over the diagonal, with
fibre genus $13$. The surface $S_D$ has fibre genus $8$ over a base of genus $2$, but the map
$S_D\to X\times Y$ is not a double Kodaira fibration.
\end{question}

\begin{question}
Which of the remaining pairs can be reached with branch curves which are \'etale over the base only? For
instance, let $X$ and $Y$ have genus $2$ and let $D\subset X\times Y$ be a smooth curve which is \'etale
of degree $k$ over $X$ and has degree $2$ over $Y$. If $[D]_2$ is the cup product of two classes one of
which is mixed, Proposition~\ref{prop:invX} gives a Kodaira fibration over $X$ with fibre genus $k+5$
and signature $4$. The surface $S_D$ is the case $k=3$; the cases $k=4,5,7,9$ would settle $(9,2)$,
$(10,2)$, $(12,2)$ and $(14,2)$.
\end{question}

\begin{question}
Proposition~\ref{prop:crit} has an obvious analogue for cyclic covers of degree $n$ and classes in
$H^1(X\times Y;\Z/n)$. Do mixed classes of order $3$ improve the triple covers of
\cite[Example~5.8]{CR} and \cite[Example~6.5]{LLR}?
\end{question}

\section{Computer verification}\label{sec:machine}

The ancillary file \texttt{anc/verify\_examples.py} (Python~3, standard library only, about one minute)
checks the cohomological statements of Sections~\ref{sec:model}--\ref{sec:D} as follows. It is not needed
for the proofs.

\emph{Method 1.} Each curve with its group action is realised as a cell complex: the vertices are the
elements of the group $G$, the edges are given by a generating vector of a Fuchsian group, and the faces
by its relators; the elements of $G$ with fixed points are read off from the stabilisers of the faces.
The classes $[D]_2$ are computed from the action of $G$ on cellular cochains and from cup products on the
barycentric subdivision. This uses neither Lemma~\ref{lem:hyp} nor explicit equations. The complexes used
are: $\Z/6$ with signature $(0;2,2,3,3)$ (genus $2$); $D_4$ acting with quotient of genus $1$ and one
branch point of order $2$ (genus $3$); $\mathrm{SL}(2,3)$ with signature $(0;3,3,4)$ (genus $2$); and,
for case~D, $\mathfrak S_4$ with signature $(0;2,2,2,4)$ (genus $4$), where the quotient by $j$ is formed
although $j$ fixes the centres of two faces.

\emph{Method 2.} The model of Lemma~\ref{lem:hyp}, with the maps of branch points written in
Sections~\ref{sec:A}--\ref{sec:D}.

\emph{Method 3} (cases B and D). Homology of the cell complex, with intersection numbers computed from the
rotation system, without cup products.

For each configuration the script enumerates all subspaces $L$ of minimal dimension which satisfy
\eqref{eq:crit}, checks that the methods agree, and checks that the subspaces $L$ written in this paper
satisfy \eqref{eq:crit}. It also checks the explicit formulas: the invariance of $f$ under $M_s$,
$M_{s'}$ and the permutations of Lemma~\ref{lem:C1} in exact arithmetic over $\mathbb Q(i)$, and the
formulas of Sections~\ref{sec:A} and~\ref{sec:B} numerically for one value of the parameter, and the
polynomial identities of Section~\ref{sec:D} in exact arithmetic for $(c_2,c_3)=(-14,-24)$ and $(0,1)$.
Finally it
checks, in the model of Lemma~\ref{lem:hyp}, that the subspaces $L$ of Proposition~\ref{prop:diag} satisfy
\eqref{eq:crit} for $g=2,\dots,5$, and those of Proposition~\ref{prop:AK} for $h=2,3,4$. The results are in
Table~\ref{tab:machine}. ``Minimal $r$'' refers to the criterion \eqref{eq:crit} only, and the numbers of
subspaces in the table are computer results which are not used in the proofs.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llcl@{}}
\toprule
 & $D$ & minimal $r$ & number of $L$, by $(\rho_X,\rho_Y)$\\
\midrule
Prop.~\ref{prop:diag}, $g=2$ & $\Delta\subset X\times X$ & $2$ & $(2,2)$: $150$\\
Prop.~\ref{prop:AK}, $h=2$ & $\Delta+\Gamma_\tau\subset C\times C$ & $1$ & $(1,1)$: $3$\\
Thm.~\ref{thm:main}(A) & $\Delta+\Gamma_s\subset X\times X$ & $2$ & $(2,2)$: $180$\\
Thm.~\ref{thm:main}(B) & $\Gamma_q+\Gamma_{q\circ b}\subset C\times Y$ & $1$ & $(1,1)$: $3$\\
Thm.~\ref{thm:main}(C) & $\Delta+\Gamma_s+\Gamma_{s'}\subset X\times X$ & $2$ &
$(1,1)$: $3$;\ $(1,2)$: $24$;\ $(2,1)$: $24$;\ $(2,2)$: $432$\\
Thm.~\ref{thm:main}(D) & image of $W$ in $X\times Y$ & $1$ & $(1,1)$: $3$\\
\bottomrule
\end{tabular}
\medskip
\caption{Output of the ancillary script. In the row of case (C), type $(2,2)$ gives two fibrations with
(fibre genus, base genus) $=(15,2)$, and types $(1,2)$ and $(2,1)$ give one fibration with $(15,2)$ and
one with $(8,3)$.}\label{tab:machine}
\end{table}

\section*{Statement on the use of AI}

This paper was produced by an AI system: Claude (model Claude Fable~5.2, Anthropic), used in a single
conversation with the contributor on 30 and 31 December 2026. The contributor asked the system what was
new in \cite{Pir}, asked it to improve on that paper, asked whether the remaining open pairs could be
obtained as well, asked it to prepare the result for submission, and asked it to check the
references. The contributor also sent three review comments on a draft (a missing hypothesis in
Proposition~\ref{prop:invX} and two imprecise statements about case~(C)), which were corrected.
Everything else is the work of the AI system: the choice of the problem and of the examples, the mathematical
arguments and proofs, the computations (Python programs written and run by the system, of which the
ancillary file is the final version), the literature search, and the whole text, including this
statement. \HumanCheck

The literature was searched with a web search tool. The cited papers \cite{BK,CR,Ham,LLR,Pir,PS} were
read in their arXiv or repository versions through an automated page reader, and the statement numbers
quoted from them were checked in that way, twice. The published versions of \cite{BK,CR,PS} were
compared in the same way; where their numbering differs, this is recorded in the list of references.
Of \cite{BD,CP,PS2,PS3} only the abstracts were read, and of \cite{Lin} the abstract and the statement
of the main theorem. The remaining references \cite{Ati,BHPV,Cat,Dol,FG,Kas,Kod,Liu,Mey,Mum} are cited
from memory and from the way they are used in the papers above; their bibliographic data were checked
against online records or other reference lists. Errors of attribution are possible and corrections
are welcome.

\end{document}